\documentclass[11pt]{article}
\usepackage[letterpaper,hmargin=1.04in,vmargin=1.02in,headheight=14pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype,amsmath,amssymb,amsthm,xcolor}
\definecolor{ink}{RGB}{17,67,82}
\usepackage[colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink,
pdftitle={Fluctuations of Poisson grains under self-similar sensing and count score selection},pdfauthor={Mark Gladden - Astra 6.3}]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\numberwithin{equation}{section}
\newcommand{\E}{\mathbb E}
\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}
\newcommand{\PP}{\mathbb P}
\newcommand{\one}{\mathbf 1}
\newcommand{\dd}{\,d}
\newcommand{\op}{o_{\PP}}
\newcommand{\Op}{O_{\PP}}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\Var}{\operatorname{Var}}
\newcommand{\Cov}{\operatorname{Cov}}
\newcommand{\Pois}{\operatorname{Pois}}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\Ai}{\operatorname{Ai}}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv\kern.12em#1}}
\newcommand{\Ga}{\Gamma}
\allowdisplaybreaks[2]
\title{\vspace{-1.65em}\bfseries\color{ink}Fluctuations of Poisson grains under\\ self-similar sensing and count score selection}
\author{Mark Gladden - Astra 6.3\\[2pt]\small EQP.ai research laboratory}
\date{}
\begin{document}
\maketitle
\vspace{-2em}
\begin{abstract}
We study two ways to measure fluctuations of stationary Poisson coverage. For a fixed finite intensity, bounded homothetic grains with a power-law size density and a separated self-similar sensor without rotations, different Charlier orders can concentrate on mutually singular address laws. At a fixed critical order with nonproportional masses, an address-weighted sum of cell integrals separates fixed logarithmic ranges of the minimum grain size in the overlap kernel. For sensor pressure $P$, the unfiltered Gaussian limit has fraction $1-P(2)/(2P'(2))$ of the full asymptotic variance. In a nested Pareto family we determine the covariance in law and the covariance recovered by independent repetitions, including their dependence on the scale filter. We also give sharp criteria for simultaneous spatial and count tests. On a continuously observed interval with known mean we allow general positive lengths with polynomially decaying residual tail and cancel a fixed number of orders to obtain summable correlations. For unit $L^2$ count scores after cancellation we couple all order budgets to a Gaussian vector clipped in count space with a marked Poisson last cell. For a window of length $n$ and mean grain length $\tau$, the largest squared integral divided by $n$ is asymptotic in probability to $2\tau\log\log n$, yet is finite almost surely with infinite mean at every positive length. We identify its typical centering, the expectation carried by rare maxima, the Brownian and Airy limits of the residual energy and relative tail probabilities when the expected number of upcrossings to level $k$ is $O(k^{-3/2})$.
\end{abstract}

\section{Two measurements of coverage}

Suppose a sensor splits into two quarter-size copies at the ends of a unit interval, with masses $4/5$ and $1/5$. At the critical second Charlier order the left copy carries $16/17$ of the limiting variance. For the whole sensor the Gaussian limit sees about $37\%$ of the asymptotic variance. We compute this fraction and use the addresses and count score integrals of the observation cells to separate the scales responsible for the discrepancy. For the unfiltered critical reading, as the number of independent scans tends to infinity, the fraction recovered by empirical variance grows linearly with the limiting ratio of log sample size to log magnification until it reaches one.

A second discrepancy occurs with ordinary length measure. On an interval of length $n$, allow the observer to choose a unit count score after seeing the path. Remove a fixed set of low orders to ensure integrability of the remaining correlations and divide the integral by $\sqrt n$. For mean grain length $\tau$, the largest squared reading is typically of order $2\tau\log b$, where $b\sim\log n/\log\log n$ is a count level defined by upcrossings. Even in a bounded window its expectation is infinite. Restricting to polynomial orders through $b$ misses a measurable gain. A cut at count $b$ spreads across roughly $\sqrt b$ orders, with a further transition on scale $b^{1/6}$.

Both results require keeping track of the measurements on a common sample. For the sensor, a normalized intersection of large grains has a mass as well as a physical size. Selecting by mass determines which intersections survive in law. For the interval, the time at a high count has a short random duration. We keep this mark jointly with the many lower counts. A fixed list of scores misses the effect of optimizing over all orders.

\paragraph{Organization.}
Section~\ref{sec:setup} sets the normalization. Sections~\ref{sec:sensor}--\ref{sec:orderproof} give the order laws and their spatial controls. Sections~\ref{sec:read} and \ref{sec:move} turn the critical variance calculation into an observable scale statistic and a sample budget. Section~\ref{sec:balls} treats simultaneous tests, including the ordinary volume criterion. The interval results start independently in Section~\ref{sec:interval}. Sections~\ref{sec:algebra}--\ref{sec:price} construct the coupling and prove the mean split. Sections~\ref{sec:transition}--\ref{sec:edge} resolve the gain from increasing the budget. Section~\ref{sec:rare} treats rare windows with a separate probability estimate. Appendix~\ref{app:airy} gives the exterior estimate used for the edge. All logarithms are natural.

\subsection{Relation to earlier results}\label{sec:lit}

\paragraph{Random grains.}
For linear observations the small-grain and small-ball limits of Kaj, Leskel\"a, Norros and Schmidt \cite[Theorem 2(iii)]{Kaj} and Breton and Dombry \cite[Theorem 2.16]{BD} already give independently scattered stable fields on density tests under their respective assumptions. In the present rescaling by $L^{-1}$ the spatial intensity is multiplied by $L^D$ and the intensity of macroscopic grains is of order $L^{-Dp}$. Smoothing a singular sensor to a unit mass on sets of volume tending to zero gives unbounded $L^q$ norms for every $q>1$ by H\"older's inequality. A uniform passage from the density statements would need additional estimates. Functional limits in other random-ball regimes are developed in \cite{BDf} and \cite[Propositions 2.1--2.2]{BG}. Other measurement geometries include the X-rays of Bierm\'e and Estrade \cite{BE} and anisotropic grain integrals with logarithmic Gaussian normalizations \cite[Theorem 2.4]{PS}.

Surgailis \cite[Proposition 2 and Remark 5]{Sur} gives a fixed-intensity leading reduction and raises the cancellation question. In the monic convention the linear coefficient is $\E[G(N)(N-\mu)]/\mu$ by orthogonality. Bierm\'e, Durieu and Surgailis \cite[Theorems 1--3]{BDS} treat common excursion drivers, a Gaussian regime with finite second moment of grain volume and lower-dimensional sections. Under their grain and test hypotheses, the stable index on a $d_0$-dimensional hyperplane section is $1+Dp/d_0$ for $0<Dp<d_0$ in the present tail notation \cite[Theorem 3(i), (4.2)]{BDS}. For the density and bounded homothetic shapes of Section~\ref{sec:setup}, the ordinary volume classification at every fixed Charlier rank, joint finite lists and the critical factor $1/2$ are earlier results of Gladden - Astra 6.3 \cite[Theorem 8.1 and Section 8.4]{G}. We use that theorem in Proposition~\ref{prop:volume}. We also use the ordered integral method of \cite[Sections 5 and 8]{G}. General Poisson integration and diagram formulas are available in \cite{LP} and \cite[Theorem 3.1]{LPST}. Related approaches to rare tuple and Gaussian approximation are \cite[Theorem 3.1]{DST} and \cite[Corollary 1.3]{DVZ}.

\paragraph{Self-similar measures.}
The spatial tilt has a deterministic precedent. Olsen \cite[Theorems 3.3, 4.1 and 4.2]{Ols} obtains multifractal tube asymptotics, normalized local limits and the distinction according to the arithmetic of log contraction ratios. His exponent $\beta(b)$ is $-P(b)$ in \eqref{pressure}. Under separation the normalized multifractal Hausdorff measure there gives a cylinder weight $a_w^b u_w^{-P(b)}$. Indeed small covers at a cylinder rescale masses by $a_w$ and radii by $u_w$, giving this factor in the defining mass and radius powers in both directions. Fixed points of the smoothing transform are classified under separate assumptions in \cite[Theorem 2.1]{AM}. A fixed-point classification alone would leave the convergence and the terminal amplitude to be established. Related exchanges of mass and length occur in inverse multifractals \cite{RM}, and renewal in log probabilities occurs in word sums \cite[Section 5]{Janson}. For the random overlap one needs the distribution of terminal intersection mass, the physical minimum size at a given mass and the effect of compensation. With nonproportional masses, strict concavity gives $P(b)>(b-1)P(2)$ for $1<b<2$, so formal substitution of the correlation dimension into that hyperplane exponent would give a different answer already at order one.

Kabluchko's independent products exhibit critical loss of variance and arithmetic subsequence laws \cite[Theorem 2]{Kab}, \cite[Theorem 1]{KabL}. For a half-variance limit in Poisson hyperbolic geometry see \cite[Theorem 2.12]{KRT}. Geometric L\'evy sums also have a varying critical fraction \cite[Theorem 1.3]{KabG}. Sample growth versus resolution in multifractal analysis \cite[Theorem 2]{Bac} and the logarithmic sample threshold in importance sampling \cite[Theorem 1.1]{CD} are relevant comparisons for repeated scans. Here the slope of the recovery curve and the interval of overlap scales read by a single scan both depend on the derivative $P'(2)$. For simultaneous tests, background includes regularity of Gaussian and L\'evy white noises \cite{Veraar,FUW}, Hilbert space L\'evy integrability \cite[Theorem 2.2]{vNR}, function-indexed mixing field limits \cite{KS} and Hilbert space Gaussian subordination \cite{DZ}. Our test basis is normalized in the original measure, even when the limiting noise is carried by a singular tilt. We need both a prelimit tail bound and the converse at the endpoint.

\paragraph{Time in count cells.}
The interval field is a stationary infinite-server queue. In its Poisson trawl representation an arrival of age $s\ge0$ with uniform height $V$ is active when $V<\PP(L>s)$. For trawl partial sums, intermittency and estimation of functionals of the trawl function see \cite{PPSV,GLT,Sau}. For exponential lengths $\rho(t)=e^{-|t|/\tau}$, so $v_j=2\tau/j$ exactly, in agreement with the immigration and death Charlier structure discussed by Griffiths \cite{Gr}. Roueff, Samorodnitsky and Soulier \cite[Theorem 5, Remark 2 and Corollary 6]{RSS} give stable limits for fixed bounded stream observables and finite-dimensional empirical results under their heavy-tail and observable continuity hypotheses. For a session adding one unit of rate, the instantaneous response $\E[G(N+1)-G(N)]$ equals the monic linear coefficient above, since $\mu\pi_{k-1}=k\pi_k$ for $k\ge1$. The standardized indicators of growing counts after cancellation require a different approximation.

The use of orthogonal scores and the choice of dimension have a substantial literature, including \cite{HK,KL,LW,Ing}. Rempa{\l}a and Weso{\l}owski \cite[Theorems 2.1--2.2]{RW} analyze Pearson statistics on growing finite alphabets of independent draws. Compare also local empirical approximations in \cite{Ein}. Here the alphabet is infinite at each length, and the durations at high counts matter. Fixed-length intervals give moving Poisson scans. Bounds, upcrossing approximations and concentration on two adjacent integers have precedents in \cite{JanScan,Alm,Pen}. See also the clumping heuristic \cite{Ald} and the analysis of congestion periods for exponential service in \cite{RMB}. We need a marked last visit jointly with a growing lower vector for general lengths. For general methods compare independent-vector coupling \cite[Corollary 2.3]{CMU} and point-process approximation by Palm coupling \cite{BB}, \cite[Theorem 3.1]{BSY}.

\paragraph{Charlier projections.}
Saigo and Sako \cite[Lemma 5.2 and Theorem 5.3]{SS} give the centered Jacobi mechanism for the arcsine law. Borodin and Olshanski \cite[Lemmas 4.3--4.4]{BO} pass from Charlier difference operators to local projections in a different scaling with a discrete Hermite limit. We give the fixed-mean calculation explicitly. Johansson \cite[Lemma 4.1, (4.5)--(4.7)]{Joh} gives the Airy limit and upper-tail bounds for the Charlier projection. The interval measurement requires a joint transfer from count observations to residual energies at two precisions.

\section{Normalization and the grain model}\label{sec:setup}

For $N\sim\Pois(\mu)$ let $\pi_k=\PP(N=k)$ and define
\begin{equation}\label{char}
 e^{-\mu z}(1+z)^k=\sum_{j\ge0}P_j(k,\mu)z^j/j!,\qquad
 e_j(k)=\frac{P_j(k,\mu)}{\sqrt{j!\mu^j}},\qquad
 c_j=\sqrt{j!/\mu^j}.
\end{equation}
The $e_j$ are a real orthonormal basis of $L^2(\pi)$. Indeed the expected product of generating functions is $\exp(\mu zz')$. For a function orthogonal to the polynomials the expectation against $(1+z)^N$ is entire by Cauchy--Schwarz, vanishes by expansion at zero and recovers each value by expansion at $-1$. If two counts have a shared Poisson part of mean $\mu\rho$ and independent Poisson remainders, the same product gives, for positive orders,
\begin{equation}\label{corr}
 \E e_j(X)e_k(X')=\one_{\{j=k\}}\rho^j .
\end{equation}

Until Section~\ref{sec:interval}, take the model of \cite[Section 8.2]{G}. A Poisson point $(y,r)$ covers $y+r^{1/D}K$ in $\R^D$, where $K$ is bounded Borel of positive volume. The intensity is $d\Lambda=dy\,\ell(r)\dd r$ with
\[
 0<\int_0^\infty\ell(r)\dd r<\infty,\qquad
 \ell(r)\sim c_\ell r^{-2-p},\qquad 0<p<1,\quad c_\ell>0 .
\]
The coverage count $X$ is stationary with
\[
 \mu=|K|\int r\ell(r)\dd r,\qquad
 \rho(h)=\frac{1}{\mu}\int |r^{1/D}K\cap(h+r^{1/D}K)|\,\ell(r)\dd r .
\]
Every bounded observation region meets only finitely many grains almost surely by integration of $C(1+r)\ell(r)$. Center integration also makes null modifications of $K$ harmless for the observed integrals, even for singular sensors. Translation continuity gives continuous $\rho$. For $h\ne0$, $0<\rho(h)<1$ by the large sizes and strict translation loss of a bounded positive-volume set. A common cover needs $r\gtrsim |h|^D$, whence $\rho(h)\le C(1+|h|)^{-Dp}$.

We use ordered compensated integrals $I_j(F)$ on $r_1<\cdots<r_j$, as in \cite[Section 5, (5.1), and Section 8.3, (8.6)]{G}. In particular
\begin{equation}\label{ordered}
 \E I_j(F)^2=\int_{\rm ord} F^2\dd\Lambda^j,\qquad
 \E|I_j(F)|\le2^j\int_{\rm ord}|F|\dd\Lambda^j .
\end{equation}
For a finite positive observation measure $\sigma$ on a compact set and bounded Borel $f$,
\begin{equation}\label{U}
 \int f(x)e_j(X(Lx))\dd\sigma(x)=c_j I_j\left(
 \int f(x)\prod_{i=1}^j\one_{\{Lx\in y_i+r_i^{1/D}K\}}\dd\sigma(x)\right).
\end{equation}
Indeed the falling-factorial expansion at a point is the off-diagonal compensated product for $P_j$. Ordering cancels the permutation factor in $P_j/j!$. The absolute expansion integrates by the factorial moment formula, with bound $2^j\mu^j\int |f|\dd\sigma/j!$ before multiplication by $c_j$. This also proves \eqref{U} for the marked restrictions used below.

The partition rule in the proof of \cite[Lemma 5.1]{G} applies to mixed kernels. In a moment, each row represents an ordered tuple. Expanding the differentials identifies point slots in blocks across rows. Slots within a row must be distinct, and singleton slots cancel against intensity terms. Each remaining partition integrates one intensity per block. Groups of rows connected by shared blocks factor, so the joint cumulant sums exactly the connected partitions. The symmetric-kernel formulas in \cite[Theorem 3.1 and Remark 3.2]{LPST} apply after extending each ordered kernel by zero and averaging over the permutations. Our kernels are bounded and supported on an enclosing set of finite intensity. The rule also gives zero covariance for distinct orders and the first identity in \eqref{ordered} since only the order-preserving match survives.

\section{Order laws on a separated sensor}\label{sec:sensor}

Let $E$ be the attractor of finitely many maps $S_i x=u_i x+t_i$ with $0<u_i<1$, at least two maps, and pairwise disjoint $S_iE$. Give the addresses independent letters with probabilities $a_i>0$, $\sum a_i=1$, and denote the image measure by $\eta$. Write $S_w$ for composition along a word, $a_w,u_w$ for products and $Y_w,Z_w$ for sums of
\[
 Y_i=-\log a_i,\qquad Z_i=-\log u_i .
\]
The empty word has unit products and zero sums. Define, for real $b$,
\begin{equation}\label{pressure}
 q_i(b)=a_i^b u_i^{-P(b)},\qquad \sum_i q_i(b)=1,\qquad
 \chi_b=P'(b)=\bar Y_b/\bar Z_b,\qquad d=P(2),
\end{equation}
with bars denoting averages under $q(b)$ and $\eta_b$ its Bernoulli image. We write $q_w(b)$ for the product of the letter probabilities. The pressure is uniquely defined by monotonicity. Implicit differentiation twice gives
\[
 P(1)=0,\qquad P''(b)=-\Var_{q(b)}(Y-\chi_b Z)/\bar Z_b,\qquad
 b\chi_b-P(b)=-\sum_i q_i(b)\log q_i(b)/\bar Z_b>0 .
\]
Thus $P$ increases, strictly concavely except when $a_i=u_i^{d}$ for all $i$, in which case $P(b)=d(b-1)$. For $1<b\le2$ put
\[
 \theta_b=\frac{P(b)}{b\chi_b},\qquad h=1-\theta_2,\qquad
 \lambda_j=Djp,\qquad T=\log L .
\]
Both $P(b)/b$ and $\theta_b$ increase strictly, $0<\theta_b<1$, and $0<h\le1/2$ since $\chi_2\le d$. Equality $h=1/2$ requires the proportional masses above. For the quarter copies in the introduction, $d=\log(25/17)/\log4$, $q_1(2)=16/17$, $\chi_2=(16\log(5/4)+\log5)/(17\log4)$. Taking $D=1$, $p=d/2$ makes order two critical and gives $h\simeq0.3671$.

A positive list $B_i$ has span $h_B$ if its entries belong to $h_B\Z$ for a maximal positive $h_B$. Write $R_{B,\zeta}$ for Lebesgue measure in the nonarithmetic case and for $h_B\sum_{k\in\Z}\delta_{\zeta+kh_B}$ otherwise. A phase is a point of $\R/h_B\Z$ and is used only when the corresponding span exists.

\subsection{Constants from one terminal intersection}

For $j\ge1$ put $1<w_2<\cdots<w_j$ and
\[
 S_\omega=K\cap\bigcap_{i=2}^j(z_i+w_i^{1/D}K),\qquad
 dM_j=c_\ell^j\prod_{i=2}^j w_i^{-2-p}\dd w_i\dd z_i ,
\]
where $\omega$ collects the ratios and relative centers. For $j=1$ take $K$ and mass $c_\ell$. Choose $\delta>0$ with $\delta\operatorname{diam}K$ smaller than the minimum gap between first pieces. With $z\in\R^D$ and last letter $i$ set
\begin{align}
 d\Ga_{i,j}&=\one_{\{\delta\le t<\delta/u_i\}}D t^{-D-\lambda_j}
                    \frac{dt}{t}\dd z\dd M_j,\qquad
 A=\eta(z+tS_\omega),\label{gamma}\\
 V_j&=\frac{c_j^2}{\bar Z_2}\sum_i q_i(2)\int A^2\dd\Ga_{i,j}
 \qquad(\lambda_j=d).\label{Vcrit}
\end{align}
Indeed $\int A\dd z=t^D|S_\omega|$ and $\int |S_\omega|\prod_{i>1}dz_i=|K|^j\prod_{i>1}w_i$. Thus every power $A^\beta$, $\beta\ge1$, has finite positive integral, with cost $O(H^{-p})$ for any ratio above $H\ge1$.

Write $\int_\times$ for integration against $\eta\otimes\eta$ over distinct first pieces. For $\lambda_j>d$ define
\begin{equation}\label{shortvar}
 g_j(t)=e^{dt}\int_\times\rho(e^t(x-y))^j,\qquad
 v_j(\xi)=\frac1{\bar Z_2}\int g_j(t)R_{Z,\xi}(dt).
\end{equation}

\begin{theorem}[Measurements by order]\label{th:sensor}
For $U_{L,j}(f)=\int_E f(x)e_j(X(Lx))\dd\eta(x)$ the following laws hold jointly for any fixed finite list of positive orders and real continuous tests on $E$, along every deterministic sequence $T\to\infty$ on which their arithmetic phases converge together. Distinct orders have independent limits, and tests at one order use a common random measure.
\begin{enumerate}
\item For $\lambda_j<d$ take $P(b)=\lambda_j$, $1<b<2$, and $\zeta=\lim(\lambda_j T/b\bmod h_Y)$. Then $L^{\lambda_j/b}U_{L,j}(f)$ has limiting log characteristic function at argument one
\begin{equation}\label{rareexp}
 \frac{1}{\bar Y_b}\sum_i q_i(b)
 \int d\eta_b(y)\int d\Ga_{i,j}\int R_{Y,\zeta}(dv)\,e^{-bv}
          \Psi(c_j e^v A f(y)),\qquad \Psi(z)=e^{iz}-1-iz .
\end{equation}
In the nonarithmetic case this is centered stable noise with positive jumps before testing, of density $C_j r^{-1-b}\dd r$ on $r>0$ per unit $\eta_b$, where $C_j=c_j^b\sum_i q_i(b)\int A^b\dd\Ga_{i,j}/\bar Y_b$. The arithmetic law is semistable.
\item For $\lambda_j=d$, $L^{d/2}U_{L,j}(f)/\sqrt T$ tends to white Gaussian noise of control $hV_j\eta_2$. Its actual limiting covariance with the reading for $g$ is $V_j\int fg\dd\eta_2$.
\item For $\lambda_j>d$, $L^{d/2}U_{L,j}(f)$ tends to white Gaussian noise of control $v_j(\xi)\eta_2$ with $\xi=\lim(T\bmod h_Z)$. These positive finite variances are also the limits of the actual variances for the constant test.
\end{enumerate}
\end{theorem}

We call the three cases rare, critical and short, respectively. The two arithmetic conditions differ. Equal masses with ratios $1/4,1/5$ have only a mass span. Quarter copies with masses $4/5,1/5$ have only a geometric span, as follows from prime factorization. Compactness gives joint phase subsequences but the phases may be constrained by one another.

\section{From intersections to address laws}\label{sec:orderproof}

\subsection{Stopping and renewal}

In \eqref{U} set $r_1=(Lr')^D$, $y_1=Ly'$, $r_i=r_1w_i$, $y_i=y_1+Lr'z_i$ for $i>1$. The ordered intensity is
\[
 (1+o(1))D L^{-\lambda_j}(r')^{-D-\lambda_j}
                     \frac{dr'}{r'}\dd y'\dd M_j
\]
as $Lr'\to\infty$. This follows by multiplying the first Jacobian by $r_1^{2(j-1)}$ for the other slots. The relative approximation is uniform in ratios since every volume is at least $r_1$. It gives a constant upper bound relative to this measure for $Lr'\ge C_0$ with fixed sufficiently large $C_0$.

For $r'<\delta$ stop each address when $r'/u_w\ge\delta$ for the first time. Before stopping, the smallest grain can meet at most one child of each visited piece by the gap condition. Hence on positive intersection mass exactly one stopped word contributes. For last letter $i$ make the substitutions $r'=u_w t$, $y'=S_w z$. Then the kernel and intensity are
\begin{equation}\label{terminal}
 a_w A_f(w),\quad A_f(w)=\int_{z+tS_\omega}f(S_w y)\dd\eta(y),\qquad
 (1+o(1))L^{-\lambda_j}u_w^{-\lambda_j}\dd\Ga_{i,j}.
\end{equation}
Conversely the terminal interval in \eqref{gamma} forces this stopping rule. The change of variables is used only on nonzero mass. We have $|A_f(w)|\le\norm f_\infty A$.

Uniformly for $\norm f_\infty\le1$, the end $r'\ge\delta$ costs $O(L^{-\lambda_j})$ in unscaled variance and first absolute moment by integrating the mass over $y'$ and bounding it by one. At $Lr'\le C_0$ the variance is $O_{C_0}(L^{-d})$. Indeed the smallest grain forces two covered sensor points within $C/L$, and the joint cover intensity is bounded. Two such points must share the word stopped at $u_w\le C'/L$ for sufficiently large $C'$ by separation. The sum of squared masses at that stopping line is
\[
 \sum_w a_w^2=\sum_w q_w(2)u_w^d\asymp L^{-d},
\]
since the ratios are between $\min_i u_i$ times the stopping threshold and that threshold. A small enough threshold gives a lower bound for close pairs as well, which identifies $d$ as the correlation dimension. These ends vanish in the rare weak law by $2P(b)/b<d$ and $P(b)/b<P(b)$, and in critical second mean.
All stopped-word estimates using the power-density envelope below are on $r'<\delta$ and $Lr'\ge C_0$. The preceding bounds handle the two physical ends.

Here are the renewal facts we use. With fixed letter law $q(b)$ the word sum with weights $q_w(b)$ is the expected sum along one infinite address. For $B=Y$ or $Z$ the visits $B_w$ have a bounded number per unit interval on every path. For continuous compactly supported $g$, the key renewal theorem for positive increments of finite mean gives
\begin{equation}\label{renew}
 \sum_w q_w(b)g(x-B_w)\longrightarrow
    \frac1{\bar B_b}\int g(v) R_{B,\zeta}(dv)
\end{equation}
as $x\to\infty$ along the indicated phase. See \cite[Section 5 and Theorem A.7, (A.11), (A.13)--(A.14)]{Janson} for word sums and the renewal theorem, applying it separately to positive and negative parts.

Here is a proof for the finite lists at hand. In the nonarithmetic case put $\beta=\sum_i q_i(b)\delta_{B_i}$ and let $U=\sum_{l\ge0}\beta^{*l}$. The translates $U(x+\cdot)$ have vaguely convergent subsequences by the unit-interval bound. Any limit $M$ satisfies $M=M*\beta$ by the renewal equation. It is invariant under translation by each $B_i$. Indeed the total variation distance of $\delta_{B_i}*\beta^{*l}$ from $\beta^{*(l+1)}$ tends to zero. Before summing the increments, the law of the letter counts with one forced $i$ has density $N_i/((l+1)q_i(b))$ relative to the ordinary multinomial counts, where $N_i$ is the number of letters $i$. This tends to one in first mean by its variance. Convolving with $M$ on compactly supported tests preserves this approximation by the uniform local bound. Iterating $M=M*\beta$ proves the invariance. The group generated by the $B_i$ is dense, so $M$ is a constant multiple of Lebesgue measure by continuity of translation on tests. The identity
\[
 1=\int_{[0,x]}\PP(B>x-y)\,U(dy)
\]
counts the unique step crossing $x$ strictly, where $B$ has law $\beta$. Its translated integrand has bounded support and finitely many discontinuities, null for $M$. Passing to the limit identifies the constant as $1/\bar B_b$. This proves \eqref{renew} in this case.

In the arithmetic case, after division by the span, the renewal coefficients tend to $h_B/\bar B_b$. Indeed the generating function is $(1-\sum_i q_i(b)z^{B_i/h_B})^{-1}$ with a simple pole at one and no other poles on or inside the unit circle by maximality. This proves the moving-phase version by continuity. The visit bound allows exponentially decaying tails. Prescribing a fixed initial word and a last letter multiplies the limit by their probabilities, by peeling off both and shifting $x$ by their increments. The shifts preserve arithmetic phase.

A second form used at criticality is
\begin{equation}\label{occup}
 \frac1T\sum_{\substack{0<Z_w<T\\ w\ {\rm ends\ in}\ i}}
 q_w(2)\,g(Z_w/T)\ \longrightarrow\
 \frac{q_i(2)}{\bar Z_2}\int_0^1 g(u)\dd u
\end{equation}
for bounded Riemann integrable $g$. For intervals use the strong law for sums of $Z$ and for letter frequencies and the deterministic $O(T)$ visit count, then approximate by steps. A fixed prefix again contributes its probability. On every closed interior strip the ratios $Y_w/Z_w$ tend to $\chi_2$ uniformly along almost every such path as $T\to\infty$. Thus cuts by a convergent threshold on $Y_w/T$ can be inserted, with the corresponding cut on $\chi_2 u$, by deleting arbitrarily small boundary strips. Whenever fixed prefixes are used to handle continuous tests, approximation by cylinder constants is uniform since the maximum diameter at depth $k$ tends to zero.

\subsection{Rare orders}

Put $x=\lambda_j T/b$, $v=x-Y_w$. The normalized kernel including $c_j$ and the leading intensity in \eqref{terminal} become
\begin{equation}\label{jump}
 c_j e^v A_f(w),\qquad q_w(b)e^{-bv}\dd\Ga_{i,j}.
\end{equation}
On $v<-B$ the variance costs $O(e^{-(2-b)B})$, and on $v>B$ the first absolute moment costs $O(e^{-(b-1)B})$ by the unit-interval bound for $Y$ and \eqref{ordered}. The same integrable bounds hold for \eqref{rareexp} using $|\Psi(z)|\le C\min(z^2,|z|)$. Keep a continuous cutoff supported in $[-B-1,B+1]$, equal to one on $[-B,B]$, and bound the ratios by $H$. The latter deletion has second moment $O_B(H^{-p})$.

For these words $Z_w/T$ can be restricted to any fixed neighborhood of $\theta_b$. Indeed on a $q(b)$ path, $Z_w/Y_w\to1/\chi_b$ and there are boundedly many visits in the retained mass window. Domination proves vanishing discarded variance. Choose the neighborhood inside $(0,1)$. Then $Lu_w$ tends uniformly to infinity, and \eqref{terminal} has uniform relative error $o(1)$. For the integral of any power of the cut jump of degree at least two, \eqref{renew} now gives the intensity in \eqref{rareexp}, with the same cutoffs. To see the spatial factor, first take a cylinder test. Its value is determined by the prescribed initial segment of $w$ for all these visits, and the last letter is weighted separately. Then approximate using the bound by $A$.

It remains to justify this jump calculation for dependent tuples. In a connected partition of a fixed number $l$ of rows with ratios bounded by $H$, choose any row and let $r$ be its smallest volume. Every volume in the diagram then lies in $[r/C,Cr]$ and all centers are within $Cr^{1/D}$ of the chosen row's first center. This follows along shared slots since each row has a common covered point, and $C$ depends only on the diagram, $H$ and $K$. Each distinct point outside the chosen row contributes a factor bounded by
\[
 Cr\int_{r/C}^{Cr}\ell(s)\dd s=O(r^{-p})
\]
for large $r$. The chosen row has bounded integrated absolute jump on the retained range and all jumps are bounded. As $r$ grows uniformly, only partitions with exactly $j$ points survive. There is one such identification, repeating the ordered tuple. Thus the limiting cumulants are precisely the power integrals just computed, with zero first cumulant. At bounded ratios the terminal region meeting $E$ has bounded centers and finite measure. The cut limit is a centered compound Poisson integral with bounded jumps, determined by its moments. This proves weak convergence for every contrast. Removing cuts proves \eqref{rareexp}. Substitution $r=c_j A e^v$ gives the stated stable density. In the arithmetic case a shift of $v$ by $h_Y$ gives discrete homogeneity with exponent $b$.

We record the uniform bound, for $R\ge1$,
\begin{equation}\label{weakbound}
 \sup_{L\ge1,\ \norm f_\infty\le1}
 \PP\{|L^{\lambda_j/b} U_{L,j}(f)|> R\}\le C R^{-b}.
\end{equation}
Splitting at $v=\log R$ gives variance $O(R^{2-b})$ below and first moment $O(R^{1-b})$ above. The small physical end has bounded scaled variance. At $r'\ge\delta$ use first moment $O(e^{(1-b)x})$ when $R\le e^x$ and variance $O(e^{(2-b)x})$ otherwise. Bounded $L$ follows by ordinary variance.

\subsection{Critical orders and the missing variance}\label{sec:critical}

Take $x=dT/2$, $v=x-Y_w$. Now the jump is $c_j e^v A_f(w)/\sqrt T$ and the leading intensity is $q_w(2)e^{-2v}\dd\Ga_{i,j}$. Each word contributes at most $C q_w(2)/T$ to variance. The physical cut $Lr'\ge C_0$ corresponds to $Z_w\le T+O(1)$ up to a strip of bounded width. On $aT<Z_w<a'T$ for $0<a<a'<1$ the density approximation is uniform. Equation~\eqref{occup}, first with cylinder tests, gives limiting covariance
\[
 (a'-a)V_j\int fg\dd\eta_2 .
\]
The omitted strips cost $O(a+1-a'+1/T)$ and the ratio tail $O(H^{-p})$. This proves the full covariance statement. More generally inserting bounded continuous factors of $Z_w/T$ in the kernels replaces $a'-a$ by the integral of their product on the strip.

For the weak limit discard $v>0$. The expectation of the absolute discarded integral is at most
\[
 C T^{-1/2}\sum_w q_w(2)e^{-v}\one_{\{v>0\}}=O(T^{-1/2})
\]
by the visit bound for $Y$. On $v\le0$ every scaled kernel is $O(T^{-1/2})$, and \eqref{occup} retains just $Z_w/T>\theta_2$ in the limit. We may restrict further to $\theta_2+\epsilon<Z_w/T<1-\epsilon$ and ratios at most $H$ at squared cost $O(\epsilon+H^{-p})+o(1)$ on this side. For any connected partition of $l>2$ rows bound the product by the largest absolute kernel squared times $(C/\sqrt T)^{l-2}$ and sum over possible largest rows. Its integrated square is bounded, and the additional points have bounded cost by the preceding anchor estimate. Thus higher cumulants tend to zero. Gaussian moment determinacy and removal of the cuts give the factor $h$. This proof also applies to the bounded continuous factors of the geometric coordinate above.

The full constant also has a pair formula. For $z\ne0$ define $\rho_*(z)$ by the integral defining $\rho(z)$ with $c_\ell r^{-2-p}$ in place of $\ell(r)$ and the original $\mu$. Then
\begin{equation}\label{checkV}
 V_j=\frac1{\bar Z_2}\int_\times \rho_*(x-y)^j .
\end{equation}
To prove this directly, let
\[
 \begin{gathered}
 J(t,z)=D c_j^2 t^{-d}\int |S_\omega\cap(S_\omega+z/t)|\dd M_j,\\
 J(t)=\iint J(t,x-y)\dd\eta(x)\dd\eta(y),\qquad
 J_\times(t)=\int_\times J(t,x-y).
 \end{gathered}
\]
Ordering the pure-power common-cover integral and putting $r_1=t^D$ gives $\int_0^\infty J(t,z)\,dt/t=\rho_*(z)^j$, using $c_j^2/j!=\mu^{-j}$. Splitting a pair at the first letter gives $J(t)=J_\times(t)+\sum_i q_i(2)J(t/u_i)$, since $a_i^2 u_i^{-d}=q_i(2)$. The cross term vanishes for $t<\delta$ by separation, and $J(t)=O(t^{-d})$ at infinity by the ratio integral bound. Integration from $\delta$ to infinity and $\sum_i q_i(2)=1$ give
\[
 \int_\times\rho_*(x-y)^j
 =\sum_i q_i(2)\int_\delta^{\delta/u_i}J(t)\frac{dt}{t}
 =c_j^2\sum_i q_i(2)\int A^2\dd\Ga_{i,j}.
\]
The last equality integrates the common translation in $A^2$, proving \eqref{checkV} and its independence of $\delta$.

For the original density, splitting a pair by longest common prefix gives the exact identity
\begin{equation}\label{pair}
 \mathcal V_j(L):=L^d\E U_{L,j}(1)^2=\sum_w q_w(2) g_j(T-Z_w),
\end{equation}
where we use the definition in \eqref{shortvar} also at equality. The diagonal is null. By scaling $r$ by $L^D$ in the common-cover integral, $L^{Dp}\rho(Lz)\to\rho_*(z)$ uniformly on the annulus of cross-piece differences. At equality $g_j$ tends at $+\infty$ to the integral in \eqref{checkV} and decays exponentially at $-\infty$. Dividing by $T$ and applying \eqref{occup} recovers the full variance formula and gives the bound $\mathcal V_j(L)\le C(1+\log^+ L)$.

For an explicit check, return to the unequal quarter copies with $a_1=4/5$, $p=d/2$ and take $K=[0,1]$, $\ell(r)=(1+p) r^{-2-p}\one_{\{r\ge1\}}$. Then $\mu=(1+p)/p$ and $\rho(z)=|z|^{-p}/(1+p)$ for $|z|\ge1$ by integration of $(r-|z|)_+$. Two points in distinct first pieces have distance distributed as $(3+X'-Y')/4$ given their order, with $X',Y'$ independent of law $\eta$. Thus
\[
 V_2=\frac{2a_1(1-a_1)}{(1+p)^2\log 4}\,
       \E\left[\left(\frac{3+X'-Y'}4\right)^{-d}\right].
\]
This fixes the full amplitude in the opening example. The variance of the limiting Gaussian is $hV_2$. More generally, put $a_1=1-\epsilon$, $a_2=\epsilon$ on the same geometry and retune $p=d/2$ each time. Direct expansion gives $d\sim2\epsilon/\log4$ and $\chi_2\sim\epsilon/\log4$, since $\epsilon^2\log(1/\epsilon)=o(\epsilon)$. Thus $h$ can approach zero.

\subsection{Short orders, independence and prescribed masks}

For $\lambda_j>d$ the positive continuous $g_j$ decays exponentially at both ends. Equation~\eqref{renew} applied to \eqref{pair} proves \eqref{shortvar} and a uniform bound on $\mathcal V_j(L)$. For cylinder tests the finite initial words shorter than the fixed depth have vanishing contribution, and the other terms give $\int fg\dd\eta_2$ by the prefix rule. Positivity of the pair kernel gives uniform approximation for continuous tests.

Restrict every volume in the compensated kernels to $r_i\le H$. The scaled squared error for the constant test is \eqref{pair} with $\rho^j$ replaced by $\rho^j-\rho_{\le H}^j$, where $\rho_{\le H}$ retains those sizes in the numerator only. It tends to zero uniformly by the exponential envelope, bounded visit counts and uniform convergence on compact sets. Multiply this bound by $\norm f_\infty^2$ for signed tests. For fixed $H$ the truncated variances converge along the same phases by the same argument. Each scaled kernel is now uniformly $o(1)$. In fact a set of diameter $O_H(1/L)$ meeting the sensor lies in one stopped piece as far as its sensor points are concerned, using threshold $C_H/L$ with sufficiently large $C_H$. There $L^d a_w^2\le C'_H q_w(2)\to0$ uniformly since the minimum stopped depth diverges. Connected diagrams have bounded additional-point cost by bounded range and $\int\ell<\infty$. The largest-kernel square argument proves joint Gaussianity also for mixed short orders. Their cross-covariances vanish by orthogonality.

For the remaining independence assertions use $\log r_1=D(T-Z_w+\log t)$. The retained rare neighborhoods are disjoint by strict increase of $\theta_b$ and can be kept below the critical strip. Bounded ratios put all slots of each retained order in its own physical size range, separated also from bounded short sizes. Poisson restrictions are independent. Taking the approximations away proves Theorem~\ref{th:sensor}.

For a preassigned centered $G=\sum_{j\ge1}\gamma_j e_j\in L^2(\pi)$ use the first nonzero order's multiplier. If that order is rare or critical its term alone survives by strict increase of $P(b)/b$ and the logarithmic factor. Indeed the short sector's scaled variance is bounded by $\norm f_\infty^2 \mathcal V_m(L)\sum_{j\ge m}\gamma_j^2$ with $m$ the first short order. If all nonzero terms are short, this bound on tails gives the whole Gaussian series in second-mean approximation. This argument requires a fixed score and gives no rule for rescaling a selected first nonzero order.

For the fixed grain law, any prescribed $j_L\to\infty$ is eventually short. In fact $\sup_{L>0}\mathcal V_j(L)\to0$ as $j\to\infty$. In \eqref{pair}, dominate $g_j$ by the exponentially decaying $g_m$ for a fixed short $m$. On compact intervals $g_j\to0$ uniformly by the strict gap of $\rho$ from one on the rescaled cross-piece annuli. Summing suprema on unit intervals and using the visit bound proves the assertion. Thus $L^{d/2}U_{L,j_L}(f_L)\to0$ in second mean for any uniformly bounded deterministic tests $f_L$.

\begin{corollary}[Prescribed masks]\label{cor:mask}
For nonproportional masses, assign each rare order its $b$ and all Gaussian orders $b=2$. At any integer depth $k(T)\to\infty$ with $k(T)=o(T)$ retain the cylinders with empirical letter vector in a fixed small ball about $q(b)$. The balls can be chosen disjoint from one another and from $q(1)$. Each mask has $\eta$-mass tending to zero. Applying its own mask changes a normalized order by $\op(1)$ on the same input. Applying a different control's mask gives $\op(1)$ on that order's scale.
\end{corollary}
\begin{proof}
Equality of two different tilts would force proportional masses by \eqref{pressure}. The frequency strong law gives mutual singularity and the stated mass limits. In fact any deterministic union of depth-$k(T)$ cylinders of vanishing $\eta_b$-mass contributes $\op(1)$. In the rare central window and retained critical strip the word contains the deciding prefix. The variance estimates there have the additional factor given by its bad-prefix probability, by the deterministic visit bounds for a fixed-width mass window or a length-$T$ geometric window divided by $T$. For short orders restrict first to $|T-Z_w|\le C$ in \eqref{pair} and use the same bound on common prefixes. All deleted tails are uniform for bounded tests. This gives the claim, also for the complements of the desired masks.
\end{proof}
These masks are prescribed before sampling. The conclusion concerns individually normalized orders and supplies no guarantee for a mask chosen from the field.

\subsection{A genuine phase obstruction}

Take $D=1$, interval $K=[0,1]$, equal quarter copies with equal masses and $p=1/6$. Then $d=1/2$ and the first two rare indices are $4/3$ and $5/3$. For both orders the constant-test laws at distinct mass phases are inequivalent under deterministic affine changes. To see this choose $\delta=3/8$. Every nonempty $S_\omega$ is an interval. Almost every translation has both endpoints off the zero-length Cantor set. The distribution function in a gap is a dyadic rational, as is clear at the finite step creating the gap. Thus all positive terminal masses are dyadic rationals almost everywhere. Mass one occurs on a set of positive measure by $1<t<3/2$ and translations covering $E$, at order two also imposing $1-w_2<z_2<0$.

Writing $D_c$ for dilation pushforward, the jump measures satisfy $\nu_\zeta=e^{-b\zeta}D_{e^\zeta}\nu_0$, $D_2\nu_0=2^b\nu_0$. At phase zero all atoms are at $c_j$ times positive dyadic rationals, including an atom at $c_j$. A dilation matching two phases therefore forces the combined scale and its reciprocal to be dyadic rationals, so the scale is $2^k$ for some integer $k$. Matching the intensity factors forces the phase difference to be $k\log2$. Negative dilation reverses the jump side and translation leaves the jump measure unchanged. Uniqueness of the infinitely divisible representation gives the obstruction. Each scalar phase can be attained along diverging magnifications, even integers by rounding since the logarithmic change is $o(1)$. A nondegenerate full affine limit would require relative scales bounded and bounded away from zero on each phase sequence, by tightness and two separated continuity intervals with positive limiting mass. The shifts must then be bounded as well. Subsequential affine limits would imply the excluded equivalence.

\section{Reading the hidden scale from cell integrals}\label{sec:read}

Assume $\lambda_j=d$ and nonproportional masses. The grain law and the sensor are known. Stop each address at its first prefix $w(x,T)$ with $Z_w\ge T$, so the physical cell diameters are bounded above and away from zero. The scale reading uses the count score integrated against $\eta$ in each such cell. Set $q_i=q_i(2)$ and
\begin{equation}\label{score}
 c(i)=q_i/a_i-1,\qquad m_2=\frac{\sum_i q_i c(i)}{\bar Z_2},
 \qquad R_T(x)=\frac{\sum_{i\ {\rm along}\ w(x,T)} c(i)}{m_2T}.
\end{equation}
The letter sum counts repetitions. The mean increment under the original letter probabilities is zero, whereas $\sum q_i c(i)=\sum q_i^2/a_i-1>0$ by strict Cauchy--Schwarz. Fix a compact interval $I$ containing $[0,1]$ and all possible scores for $T\ge1$ in its interior, which is possible since the number of letters is at most $1+T/\min_i Z_i$.

\begin{theorem}[Scale measurement]\label{th:read}
For continuous $F$ on $I$ the readings
\[
 B_T(F)=\frac{L^{d/2}}{\sqrt T}\int_E F(R_T(x))e_j(X(Lx))\dd\eta(x)
\]
satisfy jointly on finite lists
\begin{align}
 B_T(F)&\ \Rightarrow\ \sqrt{V_j}\int_{\theta_2}^1 F(u)\dd W(u),\label{read}\\
 \lim_{T\to\infty}\Cov(B_T(F),B_T(G))&= V_j\int_0^1 F(u)G(u)\dd u ,
\end{align}
where $W$ is standard Brownian motion. Fixed interval indicators are allowed. For $s>1/2$ the random functionals converge in distribution in the norm topology of periodic $H^{-s}(I)$, the dual of periodic $H^s(I)$. In that range the supremum over the unit filter ball converges in distribution to the norm of the Gaussian functional. For $s\le1/2$ the supremum over finite Fourier tests of unit cost diverges in probability.
\end{theorem}

Here $u$ records minimum physical grain radius $L^{1-u+o(1)}$ in the overlap. Disjoint intervals inside $(\theta_2,1)$ give independent Gaussian readings in the limit. A smooth filter nonzero on part of $(0,\theta_2)$ and supported there gives a reading tending to zero in probability with strictly positive limiting variance.

\begin{proof}
On $aT<Z_w<a'T$, $0<a<a'<1$, replace $F(R_T(S_w y))$ inside the ordered kernel by $F(Z_w/T)$. For a Lipschitz filter the unconditioned continuation after $w$ under $\eta$ contributes $O(T^{-1})$ in squared filter error when its letter sum is dropped. Indeed the suffix is a centered sum stopped within $O(T)$ steps. Inclusion of a step depends only on earlier letters, so cross terms vanish and the stopped second moment is $O(T)$. On a $q$ path the prefix sum divided by $Z_w$ tends to $m_2$, uniformly over these late visits. By domination,
\[
 \frac1T\sum_{aT<Z_w<a'T} q_w(2)
 \int |F(R_T(S_w y))-F(Z_w/T)|^2\dd\eta(y)\longrightarrow0 .
\]
Membership in the intersection can bias the suffix. For each error $e(y)$, Cauchy--Schwarz followed by integration in $z$ gives
\[
 \int\left|\int_{z+tS_\omega}e(y)\dd\eta(y)\right|^2\dd\Ga_{i,j}
 \le \norm e_{L^2(\eta)}^2
 \int_{\delta\le t<\delta/u_i} D t^{-\lambda_j}|S_\omega|\frac{dt}{t}\dd M_j .
\]
The constant is finite. Thus \eqref{ordered} gives a vanishing second-mean error on the same input, also with a bounded spatial factor inside the kernel. Uniform approximation gives continuous $F$. The two omitted strips cost $O(a+1-a')$ in limiting variance and $Z_w/T=1-\log(r_1^{1/D})/T+O(T^{-1})$. The bounded multiplier calculation of Section~\ref{sec:critical} proves both limits. For intervals dominate the error of continuous approximation by continuous bumps near the endpoints. By positivity of \eqref{corr}, their limiting second moments bound the error and can be made arbitrarily small.

Use the orthonormal real Fourier basis on $I$ with squared coefficient costs $(1+|\omega|^2)^s$. Uniform boundedness of the basis, covariance positivity and the constant-test bound give summably small expected squared tails in the dual for $s>1/2$. Together with finite projections this proves convergence in distribution in the dual norm topology. For $s\le1/2$ the limiting weighted covariance trace on increasing projections diverges since sine and cosine pairs have constant squared sum and the retained interval has positive length. Diagonalizing gives an upper bound $(1+\tr C)^{-1/2}$ for the Laplace transform at $1/2$ of the squared norm of a Gaussian vector with covariance $C$. Letting the projection grow after the scan limit proves escape. Even a single scan may define an unbounded functional here since it puts atomic weights on the score interval.
\end{proof}

The same cell integrals suffice asymptotically for a continuous spatial weight $f$ multiplying $F(R_T)$. Replacing $f$ by one value in each cell changes the multiplier by at most $\norm F_\infty\omega_f(C/L)$, where $\omega_f$ is its modulus of continuity. The positive covariance kernel and the normalized constant-test variance bound then give a vanishing second-mean error.

\section{A moving critical window and the number of scans}\label{sec:move}

Fix the order $j$ with $0<d/(Dj)<1$ and a compact parameter interval $[t_-,t_+]$, both independent of $T$. For large $T$ let
\begin{equation}\label{pareto}
 p_t=\frac{d-t/T}{Dj},\qquad \ell_t(r)=c r^{-2-p_t}\one_{\{r\ge1\}},
 \qquad \mu_t=c|K|/p_t,\qquad c>0 .
\end{equation}
Use a Poisson measure of intensity $dy\dd r\dd s$ for $s>0$ and retain $s\le\ell_t(r)$. These sets increase with $t$. Denote the count by $X_t$ and use $e_{j,t}$ at its own mean $\mu_t$. For continuous $f$ on $E$ observe
\[
 Y_t(f)=\frac{L^{d/2}}{\sqrt T}\int_E f(x)e_{j,t}(X_t(Lx))\dd\eta(x),
 \qquad A_v(t)=\int_0^v e^{tz}\dd z .
\]
In this section $V_j$ is \eqref{Vcrit} at $t=0$, even if zero lies outside the parameter interval.

\begin{theorem}[Nested scans and empirical covariance]\label{th:move}
For finite lists of continuous spatial tests the paths converge jointly in the Skorokhod $J_1$ topology to a continuous centered Gaussian process with covariance
\begin{equation}\label{moving}
 C_h(s,t;f,g),\qquad C_v(s,t;f,g)=
 V_j A_v(s\wedge t)\int fg\dd\eta_2 .
\end{equation}
The actual covariances converge uniformly to $C_1$. For a test with $\int f^2\dd\eta_2>0$ the fraction visible in law is $(e^{ht}-1)/(e^t-1)$, interpreted as $h$ at zero. It is $1/(1+e^{t/2})$ for proportional masses.

Take $m=m_L\to\infty$ independent copies of the entire nested scan with $\log m/\log L\to\kappa\in[0,\infty]$. The empirical covariances converge in probability uniformly on the time square to
\begin{equation}\label{budget}
 C_{h_\kappa},\qquad h_\kappa=\min\{1,h+\kappa/(2\chi_2)\}.
\end{equation}
This holds for the mean of the products and for sample-centered products with divisor $m$ or $m-1$.

For nonproportional masses, one may include the scale filters of Theorem~\ref{th:read}. For $fF(R_T)$ and $gG(R_T)$ the limits in \eqref{moving} and \eqref{budget} and the actual covariance limit use the clock
\begin{equation}\label{scaleclock}
 \int_{1-v}^1 e^{(s\wedge t)(1-u)}F(u)G(u)\dd u
\end{equation}
for fixed continuous filters.
\end{theorem}

For an unfiltered nonzero spatial test at $t=0$, the empirical fraction is $h_\kappa$, linear in $\kappa$ up to $\kappa=d$. For a filter $F$, the fraction at time $t$ is the diagonal clock \eqref{scaleclock} divided by its value at $v=1$, when the full limiting variance is positive. Take $s=t$ and $G=F$ in that clock. Use $v=h$ for one scan in law and $v=h_\kappa$ for empirical recovery. Full recovery can occur at $\kappa=0$, for example if $F$ is supported inside $(\theta_2,1)$.

At a fixed time the empirical square converges in first mean to its probability limit exactly when the omitted part of the full variance is zero. Indeed, for each version of the empirical square its expectation tends to the full variance, by independence and the covariance limit. For nonnegative $Z_L\to z$ in probability, $\E|Z_L-z|=\E Z_L+z-2\E\min(Z_L,z)$, and the bounded last term tends to $2z$.

The empirical theorem assumes independent repetitions. Splitting one observation need not supply them, and dependence can change the limit. The original tests are integrated against $\eta$. For instance, with nonproportional masses the set of addresses with frequencies $q(2)$ has full $\eta_2$-mass and zero $\eta$-mass. Its indicator and the constant one represent the same tilted square-integrability class and give different observations.

\begin{proof}
Divide each path by $c_j(t)=\sqrt{j!/\mu_t^j}$. By \eqref{U} only the restrictions of all slots to the active set now depend on time. The divided integral is a martingale for the filtration revealing these sets. Indeed conditional expectation removes every term involving a positive number of compensated new slots, by independent increments, first for simple disjoint cells and then by isometry. This remains true with any fixed cuts on tuple geometry. The enclosing observation region meets finitely many active grains at the last time almost surely. The raw factors in the expansion enter at their activation times, and intensity integrations are continuous by domination and null activation boundaries. This gives c\`adl\`ag versions. The scalar tends uniformly to $c_j(0)$.

For physical minimum $Lr'\ge1$ in the stopped region, the exact scaled intensity times squared word mass for the divided martingale is
\begin{equation}\label{exactword}
 \frac{q_w(2)}{T} e^{t(1-Z_w/T)}\dd\Ga_{i,j,t}.
\end{equation}
Here $\Ga_{i,j,t}$ uses \eqref{gamma} with terminal scale variable renamed, $\lambda_j=d-t/T$, and ratio densities at $p_t$. This is the identity $L^d a_w^2(Lu_w)^{-d+t/T}=q_w(2)e^{t(1-Z_w/T)}$. For a covariance multiply the terminal masses $A_f(w)A_g(w)$ into \eqref{exactword} at the earlier time and restore the factor $c_j(s)c_j(t)$. The terminal scale is in a fixed positive compact range, and after multiplication by $A$ the ratios have a common integrable majorant with tail $O(H^{-p_*})$, $p_*=d/(2Dj)$. Both physical ends cost $O(1/T)$ in scaled variance uniformly, as in Section~\ref{sec:orderproof} with $L^{t/T}=e^t$. Doob's squared maximal inequality at $t_+$ bounds these errors for the divided paths. The filter replacement and the approximation by cellwise values of $f$ are valid at $t_+$ by the same variance bounds, hence on the divided paths by Doob's inequality. Now \eqref{occup} gives $C_1$, including \eqref{scaleclock}. Uniformity follows also by monotonicity of divided variances with continuous limits, and polarization.

Treat a single scan and the independent copies with the same cuts. For the latter use the Euclidean vector of divided scans scaled by $m^{-1/2}$, taking $m=1$ in the single-scan calculation. The squared maximal error bounds just proved persist for the vector. Discard $v=dT/2-Y_w>(\log m)/2$. In the absolute factorial expansion each term is dominated simultaneously in time by its positive version on the greatest active set. For each unscaled copy the expectation of the supremum of the discarded absolute value is bounded by
\[
 C T^{-1/2}\sum_w q_w(2)e^{-v}\one_{\{v>(\log m)/2\}}
 \le C/\sqrt{Tm}.
\]
Thus the expected maximal vector norm of this deletion is $O(T^{-1/2})$ by summing and dividing by $\sqrt m$. In the retained variance \eqref{occup} now keeps
\[
 0<u=Z_w/T<1,\qquad \chi_2 u>(d-\kappa)/2 .
\]
At $\kappa=\infty$ there is no interior deletion. At equality $\kappa=d$ only a null boundary is in question. For $m=1$ the lower endpoint is $\theta_2$. Restrict ratios to $H$ for now. The covariance limits have the corresponding restricted terminal constant.

For a fixed contrast of times and tests the absolute retained kernel of one copy is dominated by a constant times the final positive kernel with the same cuts, bounded by $C\sqrt{m/T}$. Its squared integral is bounded. Choose a row of largest absolute kernel and integrate its square, summing over the possible choices. Each additional point costs at most $C_{H,l}r^{-p_*}$ for minimum volume $r\ge1$ in the chosen row, using the final active set and the connected-diagram bound. Thus for $m=1$ the cumulants of orders $l>2$ are $O_{H,l}(T^{1-l/2})$, proving the Gaussian finite-dimensional assertion with cuts. For general $m$ the fourth moment is at most three times the squared variance plus $C_H m/T$. Independence bounds the variance of the empirical average of squared contrasts by $C_H(1/m+1/T)$. Polarization proves convergence of the retained products at fixed pairs of times when $m\to\infty$.

For tightness let $\Delta$ be a retained divided vector increment on $[s,t]$ for one test and $V_{s,t}$ the scalar increment variance. Expanding the square of the sum of the $m$ independent squares yields
\[
 \E\norm\Delta^4\le (1+2/m)V_{s,t}^2+C_H/T .
\]
At fixed endpoints the variance limit is at most $C(t-s)$ by \eqref{exactword} and \eqref{occup}. Partition the parameter interval into comparable lengths at most $\epsilon$. Doob's fourth-moment inequality from each left endpoint and a union bound give, at any fixed positive tolerance, a limsup probability $O(\epsilon)$ of exceeding the tolerance on a piece, taking $T\to\infty$ first. Nearby points meet at most two consecutive pieces at sufficiently small distances. The supremum norms are tight by the terminal second moments. This proves tightness with continuous limits for one scan. For empirical inner products it gives uniform convergence by a finite grid and Cauchy--Schwarz, since the change of either vector costs its modulus times the other's supremum norm.

Write $X_f$ for the divided scan vector scaled by $m^{-1/2}$, $X_f^c$ for its retained version and $\norm X_*=\sup_t\norm{X(t)}_2$. Uniformly on the time square the difference of the two inner products is bounded by
\[
 \norm{X_f-X_f^c}_*\norm{X_g}_*
 +\norm{X_f^c}_*\norm{X_g-X_g^c}_* .
\]
The individual sup norms are tight by the terminal second moments and Doob's inequality. The error norms vanish in probability as the cuts are removed, taking $T\to\infty$ before $H\to\infty$. This restores the empirical products uniformly. The empirical mean of the full divided paths vanishes uniformly in probability when $m\to\infty$ by Doob's inequality and its terminal variance $O(1/m)$. Restoring the deterministic coefficients completes the proof.
\end{proof}

For example a single fixed spatial test has a Brownian limit at clock $A_h(t)$ times $\sqrt{V_j\int f^2\dd\eta_2}$. The clock depends on the coupling. Moving the active intervals in the thinning coordinate so that the two endpoint sets are disjoint preserves their marginal intensities and makes the endpoint measurements independent.

\section{Choosing spatial and count tests together}\label{sec:balls}

In this section the law of the grains is fixed. A test is initially a finite array of coefficients. Its reading is their scalar product with the array of measured coordinates. The supremum of the absolute reading over a weighted unit ball is the norm with reciprocal squared-cost weights. Convergence in distribution in this dual Hilbert norm topology gives convergence for continuous functionals such as the supremum. Data-dependent selections through discontinuous functions require separate arguments.

\subsection{The sensor criterion}

Use the constant and the real Haar differences $h_{w,r}$ on each piece $E_w=S_w E$. Take a fixed orthonormal basis of zero-mean differences constant on the first children, pull back by $S_w^{-1}$ and multiply by $a_w^{-1/2}$ on $E_w$, setting the functions to zero elsewhere. The index $r$ ranges over the number of children minus one. Cylinder approximation proves completeness in $L^2(\eta)$, and the functions are continuous on $E$. Include all short orders $j\ge m=\min\{j:\lambda_j>d\}$ and any subset of the others. For each coordinate use the multiplier of Theorem~\ref{th:sensor} at its own order. Give the array the squared cost
\begin{equation}\label{cost}
 \sum_j w_j\left(|b_{j,*}|^2+\sum_{w,r}u_w^{-2s}|b_{j,w,r}|^2\right),
 \qquad s\ge0,\quad 1\le w_j<\infty ,
\end{equation}
with nondecreasing penalties $w_j$. Define
\[
 \Omega_K(h)=\sup_{|t|\le1}\frac{|K\triangle(K+th)|}{2|K|},\qquad
 W(x)=1+\sum_{m\le j\le x}w_j^{-1}.
\]
\begin{theorem}[Sensor test ball]\label{th:ball}
Along every jointly convergent phase subsequence, convergence in distribution in the dual norm is equivalent to the simultaneous conditions
\begin{align}
 s&>d/2,\qquad
 s>\frac{P(b)-P(b/2)}{b}\quad\text{for each included rare index }b,\label{spatial}\\
 \mathcal E&=\iint W(1/\Omega_K(x-y))\dd\eta(x)\dd\eta(y)<\infty .\label{energy}
\end{align}
If any condition fails, the supremum over finite unit tests diverges in probability along the full limit $L\to\infty$. At each fixed $L>1$ it is finite almost surely.
\end{theorem}
For proportional masses the spatial thresholds agree. Otherwise the rare threshold exceeds $d/2$ and decreases with $b$, since it is half the average of $P'$ on $[b/2,b]$ and $P'$ decreases strictly. At fixed $L$ the field takes finitely many values. Completeness gives $\sum_{j\ge0}e_j(k)^2=1/\pi_k$, so Parseval in space proves the finite-window assertion, since the multipliers are bounded in $j$ for each $L$.

\begin{lemma}[Translation and the count tail]\label{lem:energy}
The energy in \eqref{energy} is finite exactly when $\sum_{j\ge m} v_j(\xi)/w_j$ is finite at any one phase, equivalently at all phases. If finite, then
\begin{equation}\label{uniformtail}
 \sup_{L>0}\sum_{j\ge m}\mathcal V_j(L)/w_j<\infty,\qquad
 \sup_{L>0}\sum_{j>J}\mathcal V_j(L)/w_j\longrightarrow0 .
\end{equation}
\end{lemma}
\begin{proof}
Write $\Delta(h)=|K\triangle(K+h)|/(2|K|)$. Translation invariance gives evenness and subadditivity, and $1-\rho(h)$ is the average of $\Delta(r^{-1/D}h)$ with weights proportional to $r\ell(r)$. We claim, uniformly in direction,
\begin{equation}\label{translation}
 1-\rho(h)\asymp \Omega_K(h).
\end{equation}
The upper bound uses $\Delta(th)\le(1+|t|)\Omega_K(h)$ and $\int(r+r^{1-1/D})\ell(r)\dd r<\infty$. The induced density of $t=r^{-1/D}$ is bounded below on some $[a,a+\epsilon]$ by the positive density tail. For $0\le z\le\epsilon/2$ integrate $\Delta(zh)\le\Delta((t+z)h)+\Delta(th)$ over its first half. Subdivision up to displacement one gives the reverse bound. Subdivision and monotonicity also imply $\Omega_K(ch)\asymp\Omega_K(h)$ for $c$ in any compact positive range.

For small $z>0$, $1+\sum_{j\ge m}(1-z)^j/w_j\asymp W(1/z)$. Keep the first $\lfloor1/z\rfloor$ indices for the lower bound and use equal-length blocks with geometric decay for the upper bound. Monotonicity of the penalties gives this comparison and comparability of $W$ under fixed positive dilations. The added one is harmless since $w_m$ is finite. Define
\[
 H(t)=e^{-dt}\int_\times W(1/\Omega_K(e^{-t}(x-y))),\qquad t\ge0.
\]
Values at times within bounded distance are comparable. Splitting by common prefix gives $\mathcal E=\sum_w q_w(2)H(Z_w)\asymp\int_0^\infty H(t)\dd t$, by comparison on consecutive visit intervals on each address, whose lengths are bounded above and away from zero.

For large $t$, $\sum_{j\ge m}g_j(-t)/w_j\asymp H(t)$ by \eqref{translation}, since the cross differences lie in an annulus. At the positive end $\sum g_j(t)/w_j\le C e^{-(\lambda_m-d)t}$ by geometric summation. On compact sets the series converges uniformly by the strict gap of $\rho$ below one on the rescaled annulus. Thus the same integrability test holds on every mesh of \eqref{shortvar}. In the finite-energy case the full forcing has summable suprema over unit intervals. The shifted visits $T-Z_w$ in \eqref{pair} have bounded counts there, and high-order tails vanish uniformly on compact intervals. This proves \eqref{uniformtail}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:ball}]
Stationarity gives $U_{L,j}(h_{w,r})$ the law of $a_w^{1/2}U_{Lu_w,j}(h_{\varnothing,r})$. A short coordinate's expected squared contribution is at most
\[
 C a_w u_w^{2s-d} \mathcal V_j(Lu_w)/w_j.
\]
By \eqref{uniformtail} the order and spatial tails are uniformly small, since $\sum_i a_i u_i^{2s-d}<1$. At criticality use $\mathcal V_j(R)\le C(1+\log^+ R)$ and divide by $T\ge1$ to obtain the same geometric bound. For a rare order, \eqref{weakbound} gives uniformly bounded moments of order $\beta<b$ of normalized bounded tests, also below unit magnification by bounded variance. The sum of the weighted absolute $\beta$ moments at depth $k$ is bounded by
\[
 C_\beta\left(\sum_i a_i^{\beta/2}u_i^{\beta(s-\lambda_j/b)}\right)^k.
\]
The base is less than one at $\beta=b$ by \eqref{spatial}, hence just below $b$. Subadditivity of the $\beta/2$ power controls the norm tail. Constant coordinates use the same bounds without word factors. This proves tightness by finite projections, which also identify the limit.

For necessity at a spatial threshold take one rare order or one short order, using $b=2$ for the latter. At a fixed phase the negative real part of the limiting log characteristic function at $f$ is bounded below by $c\int |f|^b\dd\eta_b$. For arithmetic rare noise, keep a positive finite terminal region where $A\ge a>0$. For each nonzero $f(y)$ choose a lattice lag with $e^{-h_Y}\le c_j e^v |f(y)|\le1$. The cosine loss is bounded below and $e^{-bv}\gtrsim |f(y)|^b$. The other cases follow directly from their stable or Gaussian laws.

Randomize the constant and the Haar tests through depth $n-1$ by independent standard normals times the reciprocal square roots of their costs, suppressing the fixed order weight. The resulting $G_n(x)$ has variance
\[
 D_n(x)=1+\sum_{|w|<n,r}u_w^{2s}h_{w,r}(x)^2
       \asymp1+\sum_{k<n}u_{x|k}^{2s}/a_{x|k},
\]
where $x|k$ denotes the prefix. Indeed the first-level differences have squared sum $a_i^{-1}-1$ on child $i$. By concavity,
\[
 B_n:=\int D_n^{b/2}\dd\eta_b
 \gtrsim n^{b/2-1}\sum_{k<n}
 \left(\sum_i a_i^{b/2}u_i^{sb-P(b)}\right)^k .
\]
Failure of the corresponding strict threshold makes the base at least one, so $B_n\to\infty$ even at equality. Under address density $D_n^{b/2}/B_n$ relative to $\eta_b$, the event $\int |G_n|^b\dd\eta_b\le C$ requires at least half the mass to have $|G_n|^b/D_n^{b/2}\le 2C/B_n$. Its probability is at most $2\PP(|N(0,1)|^b\le 2C/B_n)\to0$. Averaging the characteristic function at $G_n$ gives the Laplace transform of the squared limiting projected norm at a fixed positive argument. Its modulus is bounded by $\E\exp(-c\int |G_n|^b\dd\eta_b)\to0$. Thus the projected norms escape.

If the energy fails, constant tests at independent short orders suffice. By Lemma~\ref{lem:energy} the product of their squared-normal Laplace transforms $\prod_{j=m}^J(1+v_j(\xi)/w_j)^{-1/2}$ tends to zero. In either case apply finite-dimensional convergence before increasing the projection, using open upper tails for the norm. Every sequence of magnifications has a jointly convergent phase subsequence. This proves full divergence.
\end{proof}

\subsection{Ordinary volume}\label{sec:volume}

Replace $E$ by the unit cube with Lebesgue measure. For a uniformly bounded orthonormal real trigonometric basis $\phi_k$ of frequencies $\omega_k$, extended by zero, use
\[
 Z_{n,jk}=s_{n,j}^{-1}\int\phi_k(y/n^{1/D})e_j(X(y))\dd y,\qquad
 s_{n,j}=
 \begin{cases}
 n^{1/(1+jp)}&jp<1,\\
 \sqrt{n\log n}&jp=1,\\
 \sqrt n&jp>1 .
 \end{cases}
\]
The squared cost is $\sum_{j,k} w_j(1+|\omega_k|^2)^s b_{jk}^2$ with arbitrary finite $w_j\ge1$ and $s\ge0$. Let $m=\min\{j:jp>1\}$ here.

\begin{proposition}\label{prop:volume}
For all positive orders, or just $j\ge m$, convergence in distribution in the dual norm topology holds precisely for
\[
 s>D/2,\qquad \sum_{j\ge m}\frac{v_j}{w_j}<\infty,\qquad
 v_j=\int_{\R^D}\rho(y)^j\dd y .
\]
Failure gives divergence in probability over finite unit tests, despite almost sure finiteness at every $n>1$.
\end{proposition}
\begin{proof}
Finite projections converge by \cite[Theorem 8.1]{G} with coefficient $c_j$ at order $j$. For example the critical Gaussian density is $c_j^2\int |S_\omega|^2\dd M_j/2$ and the actual log variance density is twice this by \cite[Section 8.4]{G}. For the example with $\mu=6$ and $j=2$ in that section the ordered densities $16$ and $32$ are multiplied by $c_2^2=1/18$ for the unit score, giving $8/9$ and $16/9$. Short coordinates have independent normal limits of variances $v_j$ and prelimit variance at most $v_j$ by \eqref{corr} and translation Cauchy--Schwarz. Summation controls their tails. Conversely their Laplace product as in the sensor proof tends to zero if either series diverges, since the frequency sum is finite exactly for $s>D/2$.

For each remaining order retain minima up to $M n^{1/(1+jp)}$ for $jp<1$ and up to $\sqrt n$ for $jp=1$. On large dyadic minimum bands $[B,2B)$, \cite[(8.9)]{G} gives variance $O(n B^{1-jp})$ before division and $O(n)$ for all bounded minima. Orthogonal summation gives bounded scaled variance per coordinate for fixed $M$, hence small frequency tails. For the upper deletion take the norm of the kernel on any finite frequency projection first. It is at most the positive cube-intersection kernel times
$(\sum_k\norm{\phi_k}_\infty^2(1+|\omega_k|^2)^{-s})^{1/2}$ up to an order constant. The absolute factorial expansion now bounds the expected norm on the band by $C n B^{-jp}$ before division, since each size contributes $\int_B^\infty r\ell(r)\dd r=O(B^{-p})$ after center integration. Monotone passage to the full norm and band summation give scaled upper errors $O(M^{-jp})$ and $O(1/\sqrt{\log n})$, respectively. This proves tightness. Fixed-window finiteness follows by Parseval as before.
\end{proof}

\paragraph{Examples of the count criterion.}
Translating until disjoint and using subadditivity gives $\Omega_K(h)\gtrsim |h|$ near zero. For finite perimeter the upper bound follows by integrating the gradient along translates of a mollification of $\one_K$ and passing in $L^1$, since the mollified gradient has $L^1$ norm at most the perimeter. See also \cite{Galerne}. Equation~\eqref{translation} gives $v_j=O(j^{-D})$ by an exponential envelope near zero and the strict gap times integrable $\rho^m$ elsewhere. Finite perimeter gives the reverse bound by integration on $|h|\le1/j$. Thus unweighted volume tests pass the count condition for $D\ge2$, whereas intervals require $\sum (jw_j)^{-1}<\infty$. For finite perimeter on the sensor, Lemma~\ref{lem:energy} reduces the unweighted test to $d>1$ by integration of $e^{(1-d)t}$. At $d=1$, weights $(\log(e+j))^\tau$, $\tau\ge0$, pass exactly for $\tau>1$, since $W(x)\asymp x/(\log x)^\tau$ at infinity by splitting at $\sqrt x$.

For $0<\beta<1$ place adjacent intervals of lengths $k^{-1/(1-\beta)}$ on a line and keep alternate intervals. Their total length is finite. At displacement $h>0$ small, the first $\asymp h^{-(1-\beta)}$ boundaries between long intervals each contribute length $h$ to the symmetric difference. Translating the first such intervals separately and bounding the remaining length by the integral test gives the matching upper bound. Hence $\Omega_K(h)\asymp |h|^\beta$. The unweighted sensor condition becomes $d>\beta$, and ordinary one-dimensional volume now passes by $v_j=O(j^{-1/\beta})$. For the product of this grain and a unit interval in the plane, a line sensor with $\beta<d<1$ passes horizontally and fails vertically. The sampled directions enter the criterion even at fixed shape.

\section{The score chosen on an observed interval}\label{sec:interval}

We now reset the notation for a second experiment. The spatial test is constant and the entire path on $[0,n]$ is observed. Arrivals on the whole real line are Poisson of rate $0<\lambda<\infty$, with independent identically distributed lengths $L>0$ independent of arrivals and $0<\tau=\E L<\infty$. Count the half-open intervals covering each point, including arrivals before zero. Assume
\begin{equation}\label{intervalassume}
 \mu=\lambda\tau,\qquad \rho(t)=\E(L-|t|)_+/\tau\le C(1+|t|)^{-p},
 \qquad p>0,\quad m\ge1,\quad mp>1,
\end{equation}
where the integer $m$ is fixed and $\mu$ is known. For $D=1$ and an interval $K$, the grain model of Section~\ref{sec:setup} is included by translating centers to left endpoints, which preserves the product intensity, and taking length $|K|r$. Here atoms of the length distribution are allowed. Use \eqref{char} again.

For $j\ge m$ put
\[
 Z_j=n^{-1/2}\int_0^n e_j(X(t))\dd t,\qquad
 v_j=\int_\R\rho(t)^j\dd t,\qquad V(J)=\sum_{j=m}^J v_j .
\]
Set $Z_j=v_j=0$ for $0\le j<m$. Let $S(J)=S_n(J)$ be the largest squared normalized integral over the $L^2(\pi)$ unit ball of the span of $e_m,\ldots,e_J$, using closed span for $J=\infty$ and allowing the empty budget $m-1$. Write $M$ for the maximum count, $O_k$ for the time at $k$. Define for large $n$
\begin{align}
 a&=2\tau,\qquad \nu_k=n\lambda\pi_{k-1}=nk\pi_k/\tau\quad(k\ge1),\label{levels}\\
 b&=\max\{k\ge1:\nu_k\ge1\},\qquad
 d=\max\{k\ge1:\nu_k\ge b^{-1/2}\},\qquad \theta=\nu_d .\notag
\end{align}
Then $b\sim\log n/\log\log n$ and $d\in\{b,b+1\}$. The second cutoff isolates a single possibly non-Gaussian count cell.

\begin{theorem}[Price of choosing the score]\label{th:price}
At every $0<n<\infty$, $S(\infty)$ is finite almost surely and has infinite expectation. There are couplings, one per $n$, with independent standard normals $g_j$ such that
\begin{equation}\label{coarse}
 \sup_{m-1\le J\le\infty}
 \left|S(J)-\sum_{m\le j\le J\wedge b} v_jg_j^2\right|=\Op(b^{-1/2}).
\end{equation}
The order of the uniform error is sharp for paths constant beyond $b$. For any possibly data-selected $J_n\to\infty$ in probability, including infinity,
\begin{equation}\label{Wlaw}
 S(J_n)-V(J_n\wedge b)\ \Rightarrow\
 W=\sum_{j=m}^\infty v_j(g_j^2-1).
\end{equation}
On the same window the centered paths have vanishing oscillation above any deterministic diverging lower cutoff. The law of $W$ is continuous with full real support and variance $2\sum v_j^2$. We have $v_j\sim a/j$ and $\sqrt{S(\infty)}\sim\sqrt{a\log b}$ in probability. The difference $V(q)-a\log q$ tends to a finite constant exactly if $\E\log^+(1/L)<\infty$, and otherwise tends to $+\infty$.

Uniformly over \emph{deterministic} finite $J$,
\begin{align}
 \E S(J)&=V(J)+o(1),\label{meanall}\\
 \E[S(J)\one_{\{M\le d\}}]&=V(J\wedge b)+o(1),\label{meantyp}\\
 \E[S(J)\one_{\{M>d\}}]&=V(J)-V(J\wedge b)+o(1),\qquad
 \PP(M>d)=O(b^{-1/2}).\label{meanrare}
\end{align}
Equation~\eqref{meantyp} also holds at infinity.
\end{theorem}

For $J=\lfloor b^\gamma\rfloor$, $\gamma>1$, the ratio $S(J)/\E S(J)$ tends in probability to $1/\gamma$. Selection of a budget can change the mean comparison. For example take $J_n=\lfloor b^2\rfloor$ on $M\le d$ and $b$ otherwise. Then $\E S(J_n)=V(b)+o(1)$ by \eqref{meantyp}--\eqref{meanrare}, whereas $\E V(J_n)\sim2a\log b$.

\subsection{A finer approximation on the same window}

Let $U_{kj}=\sqrt{\pi_k}\,e_j(k)$, count index first, and $Y=UZ$. Write $\delta_k$ for a coordinate unit vector, $D$ with subscripts for count projections and $P_J$ for order projection on $[m,J]$. Thus $P_J$ as an operator is distinct from the monic polynomial in \eqref{char}. Use
\begin{equation}\label{proxy}
 G_k=\sum_{j\ge m} U_{kj}\sqrt{v_j}\,g_j,\qquad
 C_\theta=\frac{\sum_{i=1}^{\mathcal N_\theta} E_i-\theta}{\sqrt\theta},
 \qquad T=D_{<d}G+\delta_d\sqrt{\tau/d}\,C_\theta .
\end{equation}
Here $\mathcal N_\theta\sim\Pois(\theta)$, the $E_i$ are mean-one exponentials, and the count, the marks and the $g_j$ are mutually independent. The Gaussian series is needed only coordinatewise. In particular $T$ is a finite vector in count space.

\begin{theorem}[Count approximation at two precisions]\label{th:coupling}
The coupling of Theorem~\ref{th:price} can be chosen so that
\begin{align}
 &\PP\{M=d-1+\one_{\{\mathcal N_\theta>0\}}\}\longrightarrow1,\label{maxrule}\\
 &\norm{Y-T}_2=\op(b^{-1/2}),\qquad
   \norm{D_{\le b-F}(Y-T)}_2=\op(b^{-3})\label{finevec}
\end{align}
for a sufficiently large fixed integer $F$. Moreover
\begin{align}
 \sup_{m-1\le J\le\infty}
 \left|S(J)-\norm{P_J U^*T}_2^2\right|&=\op(b^{-1}),\label{fineenergy}\\
 S(\infty)&=\sum_{k<d}G_k^2+\frac{\tau}{d}C_\theta^2+\op(b^{-1}).\label{unlimited}
\end{align}
\end{theorem}

The vector estimate bounds the linear comparison simultaneously over the canceled unit ball, with the same query evaluated on both vectors. The finer squared estimate concerns the optima at the nested order budgets. Its proof needs bounds on mixed terms since the norm of the observed vector grows. A budget can be selected from the data and evaluated on both sides of the uniform estimate. Applying a discontinuous selection rule separately to the proxy requires its own analysis. The couplings are per window length and hold simultaneously at all its cutoffs.

\section{Count coordinates and localization}\label{sec:algebra}

The window meets a Poisson number of intervals of mean $\lambda n+\mu$. Distinct jumps do not coincide almost surely by diffuse arrival times, even with atomic lengths. Orthogonality and completeness in \eqref{char} make $U$ orthogonal on $\ell^2$ of the nonnegative integers. Its sign symmetry is
\begin{equation}\label{sign}
 U_{kj}=(-1)^{j-k}U_{jk}.
\end{equation}
Indeed $(-1)^j U_{kj}$ equals $e^{-\mu/2}\mu^{(j+k)/2}/\sqrt{k!j!}$ times
$\sum_i (k)_{\underline i}(j)_{\underline i}(-1/\mu)^i/i!$, with falling factorials, by the generating function. For $\bar e_j=n^{-1}\int_0^n e_j(X(t))\dd t$ including the actual low orders,
\begin{align}
 Y_k&=\frac{O_k}{\sqrt{n\pi_k}}-\sqrt{n\pi_k}\sum_{j<m}e_j(k)\bar e_j,\label{hist}\\
 S(J)&=\sum_{m\le j\le J}Z_j^2,\qquad
 S(\infty)=\sum_k\frac{O_k^2}{n\pi_k}-n\sum_{j<m}\bar e_j^2.\label{parseval}
\end{align}
Indeed the first vector on the right in \eqref{hist} has finite support. Apply $U^*$, remove the low orders and use Hilbert duality. The maximizing coefficients are proportional to the retained $Z_j$ if their norm is positive. The unrestricted optimum is positive since a nonzero finitely supported histogram cannot be a polynomial times $\sqrt{\pi_k}$ on all counts. At $m=1$, $S(\infty)$ is the Pearson discrepancy of the time shares multiplied by $n$.

Two counts have common Poisson part of mean $\mu\rho(t)$. By \eqref{corr}, distinct positive orders are uncorrelated even after integration. For $j\ge m$,
\[
 v_{n,j}:=\E Z_j^2=\int (1-|t|/n)_+\rho(t)^j\dd t .
\]
Since $1-\rho(t)=\E\min(L,|t|)/\tau\sim |t|/\tau$ at zero, $\rho(t)\le e^{-c|t|}$ there. Off a neighborhood of zero there is a strict gap and $\rho^m$ is integrable. Rescaling by $1/j$ gives $v_{n,j}\sim v_j\sim a/j$ as $j\to\infty$, uniformly for $n\ge n_0>0$, since the triangular factor after rescaling tends to one uniformly in those windows for each fixed rescaled argument. The extra factor $1-\rho$ gives $v_j-v_{j+1}=O(j^{-2})$. Thus $\E S(\infty)=\infty$, while
\begin{equation}\label{tracediff}
 \sum_{j\ge m}(v_j-v_{n,j})
 =\int \min(|t|/n,1)\frac{\rho(t)^m}{1-\rho(t)}\dd t=o(1)
\end{equation}
by domination for $n\ge1$. This proves \eqref{meanall}.

For additive centering compare with $(1-|t|/\tau)_+$, whose powers have integrals $a/(j+1)$. The differences are nonnegative. Near zero the derivative of $s^m/(1-s)$ between the two correlations is comparable to $t^{-2}$. Consequently summability of the differences is equivalent to $\int_0^\epsilon \E(t-L)_+\,dt/t^2<\infty$. For $L<\epsilon$ the inner integral with length fixed is $\log(\epsilon/L)-1+L/\epsilon$, proving the criterion.

The expected number of upcrossings to $k$ is $\nu_k$, since insertion of an arrival requires $k-1$ just before it. Thus
\begin{equation}\label{exceed}
 \PP(M\ge k)\le\sum_{i\ge k}\pi_i+\nu_k .
\end{equation}
Stirling's formula and $\nu_{k+1}/\nu_k=\mu/k$ give the asserted scales, with
\begin{equation}\label{numax}
 1\le\nu_b<b/\mu,\qquad b^{-1/2}\le\theta\le C\sqrt b,\qquad
 \nu_{d-1}\ge c\sqrt b,\qquad \nu_{d+1}<b^{-1/2}.
\end{equation}
Indeed $d=b$ if the next rate is below the threshold, in which case $\nu_b<\sqrt b/\mu$. Otherwise $\nu_{b+1}<1$ and $\nu_{b+2}<\mu/(b+1)$. Any fixed power of $b$ is $o(n^\epsilon)$ for every $\epsilon>0$.

\begin{lemma}[Localization]\label{lem:local}
For positive integers $l$,
\begin{equation}\label{momentrow}
 \sum_k(k-j)^{2l}U_{kj}^2
 \le [l+\mu+2\sqrt{\mu(j+l+1)}]^{2l},
\end{equation}
also with rows and columns interchanged. Write $r=2\sqrt\mu$. For $j\le b+C\sqrt b$ the squared mass at $|k-j|>(r+\epsilon)\sqrt b$, summed also over these $j$, is $O_A(b^{-A})$ for every fixed $A>0$ and every fixed $C,\epsilon>0$. Below we call this negligible to all powers.
\end{lemma}
\begin{proof}
By differentiation of \eqref{char}, multiplication by count in the order basis has Jacobi matrix $\mathcal J$ with diagonal $j+\mu$ and adjacent entries $\mathcal J_{j,j+1}=\sqrt{\mu(j+1)}$. The left side of \eqref{momentrow} is $\norm{(\mathcal J-jI)^l\delta_j}^2$. Compress to distance $l$ first, since no path can go farther in $l$ steps. The absolute row sums bound the operator norm there. Use \eqref{sign} and take $l=\lceil C_0\log b\rceil$ with $C_0$ sufficiently large depending on $A,\epsilon,\mu$ for the tail statement.
\end{proof}

Extend the independent normals to all indices and let $\eta_k=(Ug)_k$ rowwise. These are independent standard normals, with the inverse relation in second mean. The notation $\eta_k$ here refers only to these normals. We will repeatedly use
\begin{align}
 \E Y_k^2&\le \E G_k^2=\sum_j U_{kj}^2v_j\sim a/k,\qquad
 \E G_k^2\le C/(1+k),\label{Gvar}\\
 \E|G_k-\sqrt{v_b}\eta_k|^2&=O(b^{-2})\quad (|k-b|\le C\sqrt b).\label{flatrow}
\end{align}
For the first estimate use the diagonal covariances and localization at $b=k$. For the second use $|\sqrt{v_{j+1}}-\sqrt{v_j}|=O(j^{-3/2})$ in a band of width $O(\sqrt b)$ and Lemma~\ref{lem:local} outside. Coordinatewise covariance computations are justified by finite sums and second-mean limits, since the covariance multipliers are bounded.

\section{A Gaussian approximation below the last cell}\label{sec:gauss}

Put $K_0=b-F$ for a large fixed $F$. We first prove that for $h=d-1$, and also for $h=d$ along any subsequence with $\theta\to\infty$, a coupling satisfies
\begin{equation}\label{two}
 \norm{D_{\le K_0}(Y-G)}=\op(b^{-3}),\qquad
 \norm{D_{(K_0,h]}(Y-G)}=\op(b^{-1/2}).
\end{equation}
Here and below undecorated vector norms are Euclidean or $\ell^2$ norms.

\subsection{Preserving cancellation under truncation}

The integrands in \eqref{hist} are
\[
 f_k(x)=\one_{\{x=k\}}/\sqrt{\pi_k}-\sum_{j<m}U_{kj}e_j(x)
       =\sum_{j\ge m}U_{kj}e_j(x).
\]
Condition the entire integrand on the process of lengths at most $H$. This averages the independent deleted count back into the score. In \eqref{char} the conditional generating function changes the mean to $\mu_H=\lambda\E[L\one_{\{L\le H\}}]$ while each original normalizing denominator stays fixed. Thus the covariance multipliers of the conditional terms and errors at order $j$ are respectively
\[
 \rho_H(t)^j,\qquad \rho(t)^j-\rho_H(t)^j,\qquad
 \rho_H(t)=\E[(L-|t|)_+\one_{\{L\le H\}}]/\tau .
\]
The second formula follows by orthogonal projection, and the expansion passes in second mean to $f_k$. Deleting long intervals inside the old polynomial without this averaging could introduce low orders.

For some $\delta>0$,
\begin{equation}\label{cuterror}
 \sup_{j\ge m}\int(\rho^j-\rho_H^j)\le C H^{-\delta}.
\end{equation}
In fact $\norm{\rho-\rho_H}_\infty\le2\rho(H/2)=O(H^{-p})$. For $j>H^\epsilon$ use $v_j=O(H^{-\epsilon})$. Otherwise integrate the pointwise error through $|t|\le H^\epsilon$ and the $\rho^m$ tail beyond, at costs $O(H^{2\epsilon-p})$ and $O(H^{-\epsilon(mp-1)})$, taking $0<2\epsilon<p$.

Choose $H=b^u$, $u\delta>24$, and complete blocks of length $B=b^w$, $w>u+25$, separated by gaps of length $2H$. Drop the gaps and the last remainder. The retained conditional block vectors are independent, using arrivals only back to $H$ before each block. The total squared-mean error through $h$ is at most
\begin{equation}\label{blockerror}
 C b(H^{-\delta}+H/B+B/n).
\end{equation}
Indeed per coordinate use \eqref{cuterror}, and for the discarded time set bound the normalized double covariance integral by its time fraction times the integrated covariance. The latter is bounded by \eqref{Gvar}. The retained sum has covariance given by compressing $U\diag(w_j)U^*$ to these counts, with $w_j=0$ below $m$ and otherwise
\[
 w_j=(\text{retained fraction})\int(1-|t|/B)_+\rho_H(t)^j\dd t .
\]
Since $\rho_H$ is supported on $[-H,H]$, $0\le v_j-w_j\le C(H^{-\delta}+H/B+B/n)$. Its Gaussian replacement therefore couples to $G$ using the same $g_j$ at the squared cost \eqref{blockerror} by $(\sqrt v-\sqrt w)^2\le v-w$.

\subsection{Two third-moment estimates}

Let $B_{ik}$ denote the contribution of retained block $i$ at count $k$, including the division by $\sqrt n$. By conditional Jensen we may first bound moments for the original integrals. Since $\E|f_k(N)|^3\le C/\sqrt{\pi_k}$ and $\pi_{K_0}$ is eventually the minimum through $K_0$,
\[
 \sum_i \E\norm{(B_{ik})_{k\le K_0}}^3
 \le C b^{3/2}B^2/\sqrt{n\pi_{K_0}} .
\]
This follows by Jensen over the block and $\norm x^3\le\sqrt{\dim x}\sum |x_k|^3$. Now $n\pi_{b-F}\ge c_F b^{F-1}$ by factorial recursion. Take $F>4w+50$, so the displayed bound still vanishes after multiplication by $b^{15}$.

For the other counts we must use the short duration of a visit. Given $X(0)=k$, $X(t)$ has the law of independent $\mathrm{Bin}(k,\rho(t))$ plus $\Pois(\mu(1-\rho(t)))$. Thus for fixed $i\ge0$,
\begin{equation}\label{stay}
 \PP(X(t)\ge k-i\mid X(0)=k)\le C_i e^{-c k\min(|t|,1)} .
\end{equation}
Indeed exponentiate the number of new arrivals minus losses, using the bound
$e^{i+\mu(e-1)}(1-(1-e^{-1})(1-\rho(t)))^k$ and $1-\rho(t)\gtrsim\min(|t|,1)$. For an integer $l\ge2$ and a block of length $B'$ bounded by a fixed polynomial in $k$, we obtain
\begin{equation}\label{pulse}
 \E\left(\int_0^{B'}\one_{\{X(t)=k\}}\dd t\right)^l
 \le C_l B'\pi_k k^{1-l}
\end{equation}
for large $k$. Order the times, condition at the first, then bound the joint probability at the others by the geometric mean of their individual conditional bounds. Each integrated $(l-1)$st root in \eqref{stay} costs $O_l(1/k)$. No Markov property is used. For $K_0<k\le h$, \eqref{pulse} gives
\[
 \sum_i \E|\sqrt b B_{ik}|^3
 \le C b^{3/2}/(k^2\sqrt{n\pi_k})+C b^{3/2}B^2/\sqrt n
 \le C'/\sqrt{\nu_k}+o(1).
\]
The second term uses Jensen for the fixed polynomial subtraction. There are only boundedly many such coordinates and their rates tend to infinity.

\subsection{Replacement and a restricted moment bound}

Multiply the first group by $b^3$ and the second by $\sqrt b$. Smooth by an independent centered Gaussian of diagonal covariance $\Sigma$ with coordinate standard deviations $b^{-1}$ and $\epsilon$, respectively. Its norm is $\Op(b^{-1/2}+\epsilon)$. A test bounded by one after convolution has third directional derivative bounded by $C\norm{\Sigma^{-1/2}z}^3$ in direction $z$, by differentiating the Gaussian density in the single whitened direction and integrating its absolute derivative. Replace independent blocks successively by centered Gaussian vectors of matching covariances. Taylor expansion through order two cancels. For a Gaussian block the third norm moment in any transformed coordinates is bounded by a constant times the corresponding original third moment, using the Gaussian fourth moment bound by three times the squared trace and Jensen. Thus the smoothed total variation error tends to zero for fixed $\epsilon$, by the preceding bounds with costs $b^{12}$ on the unscaled first group and $\epsilon^{-3}$ on the already scaled second group.

Take $\epsilon$ to zero sufficiently slowly. Couple the smoothed vectors by their common density part and then draw the original vectors conditionally. The scaled difference tends to zero in probability. Together with \eqref{blockerror} this proves \eqref{two}. All such joins use regular conditional laws on standard Borel spaces, including countable products and marked point configurations.

For the retained sum $B^{\rm ret}$ we also have
\begin{equation}\label{fourlow}
 \E\norm{D_{\le K_0}B^{\rm ret}}^4=O((1+\log b)^2).
\end{equation}
The sum of the individual block fourth norm moments here is at most $C b^2 B^3/(n\pi_{K_0})=o(1)$ by the crude Jensen estimate of order four. In the expansion, singletons vanish and paired terms are at most three times the square of the total covariance trace, bounded by \eqref{Gvar}. This estimate is for the retained low counts only.

\section{Inserting a crossing and isolating the last cell}\label{sec:palm}

\subsection{Local comparison for high counts}

Let $N_k$ denote the actual number of upcrossings to $k$. Put
\[
 A_k=kO_k/\tau,\qquad
 c_k^{\rm hit}=\frac{\tau}{k\sqrt{n\pi_k}}=\sqrt{\frac{\tau}{k\nu_k}}.
\]
We abbreviate $c_k^{\rm hit}$ to $c_k$ in the rest of the interval argument, where ordered-integral multipliers are no longer used. Work with $k\to\infty$, $n$ bounded below by a positive constant and $\nu_k$ bounded. Bias the window law by $N_k$. Then for bounded measurable $F$ of the observation,
\begin{equation}\label{biased}
 \E[N_k F]=\nu_k\E F^* .
\end{equation}
The starred path can be constructed with an ordinary path as follows. Pick a uniform time $T_0$ in the window independently. Delete its covers, replace them by $k-1$ independent fresh covers from normalized intensity there, and insert an arrival with ordinary length at $T_0$. Keep the rest. Indeed the Poisson insertion identity singles out an arrival at integrated rate $\lambda\dd t$ and requires exactly $k-1$ prior covers, of probability $\pi_{k-1}$. Conditional on that count the outside process is independent and unchanged. The identity itself follows on the finite intensity set meeting the window by conditioning on its count, singling out each possible point and using $s\PP(\Pois(v)=s)=v\PP(\Pois(v)=s-1)$.

\begin{lemma}[A marked crossing]\label{lem:insert}
In this coupling, with a mean-one exponential $E$ independent of the ordinary path, one has
\begin{align}
 \PP(N_k^*=N_k+1)&\to1,\qquad A_k^*=A_k+E+\op(1),\label{addone}\\
 Y^*-Y&=c_k E\delta_k+\op(c_k)\quad\text{in }\ell^2,\label{spike}\\
 \norm{D_{\le k-s}(Y^*-Y)}&=\Op(c_k k^{-s/2})\quad\text{for every fixed integer }s\ge1.\label{lower}
\end{align}
\end{lemma}
\begin{proof}
A fresh cover has length-biased length and uniform position within it. Its age and residual each have survival $\rho(t)$ for $t\ge0$, with possible dependence. Choose $R=k^z$, $z>1$, $zp>2$. The probability any changed interval leaves the two-sided neighborhood of radius $R$ is at most $2(k+\mu)\rho(R)+\PP(L>R)=o(1)$. An ordinary visit to $k$ or higher there has probability $O(\pi_k+R\pi_{k-1})=o(1)$ by \eqref{exceed}.

Moving out from $T_0$ in either direction, the $k-1$ covers thin with survival $\rho(t)$ and the independent outside count is Poisson with mean $\mu(1-\rho(t))$. Add at most one for the new arrival on the right. The bound \eqref{stay} therefore applies with changed constants for levels at least $k-i$. For the past one may reflect the intervals by $(x,L)\mapsto(-x-L,L)$, which preserves intensity up to endpoint conventions. The expected time at such levels in the neighborhood is $O_i(1/k)$. Also the expected number of further outward births there seeing at least $k-i$ is $O_i(1/k)$ by insertion in the outside process, since an outward birth after time zero cannot cover the origin of that direction. With probability tending to one the past never reaches $k$ locally and the future has exactly one stay at $k$ with no return, using $i=1$ and unit jumps.

Let $D_k$ be the minimum of the fresh right residuals and the new length. This random variable is independent of the ordinary path and
\[
 \PP(kD_k/\tau>x)=\rho(\tau x/k)^{k-1}\PP(L>\tau x/k)\longrightarrow e^{-x}
 \quad(x\ge0).
\]
The stay fits in the window with probability tending to one by tightness of $kD_k$, uniform $T_0$ and $nk\to\infty$. It also fits in the neighborhood. Couple $kD_k/\tau$ to $E$ by quantiles and, if necessary, draw the fresh data conditionally. This proves \eqref{addone}.

For \eqref{lower} use \eqref{hist} divided by $c_k$. The multiplier of occupation at $i$ is $(k/\tau)\sqrt{\pi_k/\pi_i}$. For each fixed $k-i\ge s$ the squared ratio factor $\pi_k/\pi_i$ is $O(k^{-(k-i)})$ and biased time there is $\Op(1/k)$ locally. For $i\le k-s'$ with a large fixed $s'>2z+2+s$, unimodality bounds the ratio by $O_{s'}(k^{-s'})$. Sum occupation over all these levels using $2R$. For the ordinary path the expected sum of the scaled raw terms on the neighborhood is bounded by $C k^{1+z}\sqrt{\pi_k}\sum_i\sqrt{\pi_i}$, negligible to all powers of $k$. The change of the low polynomial subtraction has norm bounded by $k\sqrt{\pi_k}/\tau$ times the sum of changes of the finitely many unnormalized integrals by orthogonality. The corresponding expected absolute integrals on the neighborhood are polynomial in $k$ by the conditional count law. Outside, all changes vanish with high probability. This proves \eqref{lower}, and including the top stay proves \eqref{spike} since neither path visits higher levels locally with high probability.
\end{proof}

\subsection{The last cell at bounded rate}

For some fixed $0<\epsilon_0<\min(p,1)$ and $1\le j<m$ we have
$\E\bar e_j^2\le C n^{-\epsilon_0}$ by \eqref{corr} and \eqref{intervalassume}, increasing the constant if $n$ stays bounded below. Consequently
\begin{equation}\label{exactlast}
 Y_d=\sqrt{\tau/d}\,(A_d-\theta)/\sqrt\theta+\op(b^{-1/2}),
\end{equation}
since $\bar e_0=1$, $n\pi_d=\tau\theta/d$ and the remaining polynomial factors at $d+O(1)$ are beaten by $n^{-\epsilon_0}$. We distinguish three subsequence regimes.

Suppose $\theta\to\theta_0\in(0,\infty)$. Let $L_n'$ be the lower vector of $Y$ through $d-1$, with the two scalings $b^3,\sqrt b$ of \eqref{two}. By \eqref{lower}, $(L_n')^*-L_n'\to0$ in probability in its Euclidean metric, using $s=F$ and $s=1$ respectively. For every fixed $l\ge1$ and every function $f$ bounded by one and 1-Lipschitz on the vector and time variables, \eqref{biased} and \eqref{addone} give uniformly
\[
 l\,\E[f(L_n',A_d)\one_{\{N_d=l\}}]
 =\theta\,\E[f(L_n',A_d+E)\one_{\{N_d=l-1\}}]+o(1).
\]
The errors are uniform since the changes in the arguments truncated at distance two have vanishing expectation. On $N_d=0$ the occupation is zero except possibly if $X(0)\ge d$, of probability $o(1)$. Convolution in time with the independent exponential preserves the test bounds. Iteration gives the $l$th subprobability law, to $o(1)$ on these tests, as $\theta^l/l!$ times the zeroth vector sublaw with a sum of $l$ independent exponentials. Summing first on tests ignoring time and using $\E N_d=\theta$ to control the tail identifies the zeroth vector sublaw as $e^{-\theta}$ times the unconditional vector law to $o(1)$. Reinserting time and summing gives bounded Lipschitz distance $o(1)$ from the product of the lower law with $(\mathcal N_\theta,\sum_{i\le \mathcal N_\theta}E_i)$, using discrete metric on the crossing number.

This argument allows the vector dimension to vary. In fact distance $\epsilon$ on bounded Lipschitz tests gives the closed-set inequalities with radius and slack $\sqrt\epsilon$, by using a linear cutoff of that width multiplied by $\sqrt\epsilon$. This gives an $\op(1)$ distance coupling by the coupling theorem of Strassen \cite{Str}. To see the needed implication directly, partition a compact set carrying all but $\epsilon$ of both laws into finitely many Borel cells of diameter at most $\epsilon$. Match cells whose closures have distance at most $\sqrt\epsilon$. For every collection on the first side, apply the closed-set inequality to the union of its closures. The total available neighboring mass is at least the requested mass minus $\sqrt\epsilon+\epsilon$. The finite max-flow min-cut theorem therefore matches all but $O(\sqrt\epsilon)$ of the two laws. Within matched cells sample conditionally, at distance at most $\sqrt\epsilon+2\epsilon$, and couple the residual masses arbitrarily. Let $\widetilde L_n$ be the lower vector on the product side. Given $\widetilde L_n$, draw the entire Gaussian input from its conditional law in \eqref{two} using fresh randomness. This input is independent of the product-side marked counts because $\widetilde L_n$ is independent of them. The scaled lower error tends to zero by the triangle inequality. Equation~\eqref{exactlast} gives the stated last-coordinate precision. The crossing indicator agrees with the Poisson indicator with probability tending to one.

If $\theta\to0$, \eqref{exceed} and \eqref{exactlast} give $\sqrt b Y_d\to0$ in probability. Also $C_\theta\to0$ in probability, so independent replacement works and both crossing indicators vanish with high probability.

\subsection{The last cell at diverging rate}

When $\theta\to\infty$, \eqref{two} includes count $d$. To isolate its innovation write $G=B\eta$ rowwise with $B=U\diag(\sqrt v)U^*$ and $\eta=Ug$. By symmetry and \eqref{flatrow}, replacing $\eta_d$ in the lower vector by an independent copy costs $\Op(b^{-1})$ there in total. Through $K_0$ we need a smaller error.

On $[b/2,2b]$ let $f(t)=(\int\rho(h)^t\dd h)^{1/2}$. Its derivatives of order $l\le9$ are $O_l(b^{-1/2-l})$. Indeed for the integral use $|\log\rho|^l\rho^t\le C_l t^{-l}\rho^{t/2}$ with the zero convention, then differentiate $f^2$ inductively using $f(t)\asymp t^{-1/2}$. Taylor-expand at $d$ through degree eight. The remainder multiplied by $U_{dj}$ has row norm $O(b^{-5})$ by \eqref{momentrow} with $l=9$, since $b^{-19/2}b^{9/2}=b^{-5}$. Outside the interval the polynomial growth is absorbed by Cauchy--Schwarz, higher fixed moments in \eqref{momentrow} and the all-powers tail. By \eqref{sign}, conjugation of the order index by $U$ is the Jacobi matrix with alternating sign conjugation, so the polynomial has bandwidth eight in count space. It cannot reach $K_0$ from $d$. This proves the required $\op(b^{-3})$ error there.

Keep the original $\eta_d$ for the last cell alone. By \eqref{flatrow} it gives $G_d=\sqrt{v_b}\eta_d+\Op(b^{-1})$. The characteristic function of $C_\theta$ has logarithm $\theta((1-it/\sqrt\theta)^{-1}-1-it/\sqrt\theta)\to-t^2$ at argument $t$. Since $b v_b\to2\tau$, quantile coupling therefore replaces the last Gaussian by $\sqrt{\tau/d}\,C_\theta$ with $\op(b^{-1/2})$ error. Complete the marked Poisson input conditionally. The modified lower normals extend to a full standard Gaussian sequence by applying $U^*$ to the modified innovations. It is independent of the compound input.

\subsection{Maximum and vector remainder}

For $i=d-1$ or $d$ when $\nu_i\to\infty$, \eqref{hist}, \eqref{Gvar} and the low-order estimate before \eqref{exactlast} imply $\PP(O_i=0)\to0$. Indeed the constant subtraction times $\sqrt i$ equals $\sqrt{\tau\nu_i}$ and the other subtractions are negligible, whereas $\sqrt iY_i$ is tight. Since $\PP(M>d)=O(b^{-1/2})$, this proves \eqref{maxrule} in all regimes, with the initial tail negligible in the bounded case. On $M\le d$ all coordinates above $d$ contain only low subtractions. For fixed integer $s\ge1$ the factorial tail and the low-order estimate yield
\begin{equation}\label{Ytail}
 \E[\norm{D_{\ge d+s}Y}^2\one_{\{M\le d\}}]\le C_s n\pi_{d+s}
 =O_s(b^{-3/2-(s-1)}).
\end{equation}
Indeed $\sum_{i\ge d+s}\pi_i(1+i^{2m}n^{-\epsilon_0})=O_s(\pi_{d+s})$ and \eqref{numax} applies. This proves \eqref{finevec}. To pass from the three subsequence regimes to the original sequence, choose for each $n$ a coupling within $1/n$ of the infimum expected sum of the two scaled errors truncated at one and the maximum mismatch indicator. Every subsequence has a further subsequence where the infimum tends to zero, proving the assertion.

\section{Uniform energies and the expectation split}\label{sec:price}

Write
\[
 Q=U^*D_{\le b}U,\qquad
 Z^{\rm G}=U^*D_{\le b}G=Q\diag(\sqrt v)g .
\]
The last expression uses the finite count projection, and $\E\norm{Z^{\rm G}}^2=O(1+\log b)$ by \eqref{Gvar}.

\begin{lemma}[A uniform mixed term]\label{lem:cross}
For $i=b+O(1)$,
\begin{equation}\label{mixed}
 \sup_J|\ip{P_J U^*\delta_i}{Z^{\rm G}}|=\Op(b^{-1/2}).
\end{equation}
\end{lemma}
\begin{proof}
Below order $b/2$ the row is negligible to all powers by Lemma~\ref{lem:local}. On orders at least $b/2$ the Gaussian covariance operator has norm $O(1/b)$. Indeed input normals above $b/3$ use $v_j\le C/b$ and contraction. For lower inputs the squared Hilbert--Schmidt norm of $I-Q$ on their columns is $\sum_{j<b/3,k>b}U_{kj}^2$, negligible to all powers, and the identity term does not reach the requested orders. Thus each partial-sum increment in \eqref{mixed} has variance bounded by $C/b$ times the increment of the clock summing $U_{ij}^2$ on these orders, of total length at most one.

For a finite set of indices choose a representative in every occupied dyadic clock interval at each depth. The differences from the parent representatives at depth $l$ have standard deviations at most $C b^{-1/2}2^{-l/2}$. The expected maximum of at most $2^l$ such absolute Gaussians is bounded by this times $C\sqrt{l+1}$ by the Gaussian tail bound. Equal clock values have identical sums almost surely. Summing over depths and including the first value gives the required bound in expectation for the high part, uniformly in the finite set. Monotone convergence proves \eqref{mixed}.
\end{proof}

The difference $U^*T-Z^{\rm G}$ is a single row $U^*\delta_d$ with coefficient $\Op(b^{-1/2})$ since $d=b$ or $b+1$, $\E C_\theta^2=2$ and \eqref{Gvar} holds. Thus \eqref{mixed} holds with $U^*T$ as well. In $Y-T$ the parts through $K_0$ and above $d+6$ have norm $\op(b^{-3})$ by \eqref{finevec} and \eqref{Ytail}. On the remaining bounded number of rows each error is $\op(b^{-1/2})$. Expand projected squares using Cauchy--Schwarz for the former terms and \eqref{mixed} for the latter. This proves \eqref{fineenergy} and
\begin{equation}\label{Genergy}
 \sup_J\left| S(J)-\norm{P_J Z^{\rm G}}^2\right|=\Op(b^{-1}).
\end{equation}
Orders below $m$ in $Z^{\rm G}$ are negligible to all powers in second mean by applying $I-Q$ to the fixed low columns, since $v_j=0$ there. The changed row has the same negligibility in probability at these orders. Orthogonality proves \eqref{unlimited}, completing Theorem~\ref{th:coupling}.

\subsection{Comparison with a hard order cutoff}

Fix $C_1>r=2\sqrt\mu$ and $j_0=\lfloor b-C_1\sqrt b\rfloor$. Through $j_0$, $Z^{\rm G}$ differs from $\diag(\sqrt v)g$ by a negligible error to all powers in squared mean, since the sum of squared row norms of $I-Q$ there is $\sum_{j\le j_0,k>b}U_{kj}^2$. Above $j_0$ the expected energy of $Z^{\rm G}$ is $O(b^{-1/2})$. Indeed only counts $b-C_2\sqrt b\le k\le b$ matter, for fixed $C_2>C_1+r$, by localization applied to the other count rows and bounded covariance operator of $G$. The relevant counts have this total energy by \eqref{Gvar}. The independent comparison sum from $j_0+1$ to $b$ has the same order of expected energy. Positivity and \eqref{Genergy} prove \eqref{coarse}.

The centered independent series in \eqref{Wlaw} converges almost surely and in second mean as $\sum v_j^2<\infty$. Its maximal tail tends to zero in probability, giving the uniform oscillation and diverging-budget assertions by \eqref{coarse}. At a fixed finite budget the centered law is the corresponding finite sum in the limit. The first summand of $W$ has a density. Finite partial sums have positive density in the interior of $[-V(q),\infty)$ and the independent tail variance tends to zero. Since $V(q)\uparrow\infty$, the support is all of $\R$. Any fixed interior quantile of $W$ supplies an asymptotic cutoff for the squared statistic centered by $V(J\wedge b)$ at diverging budgets, including selected budgets. This is model-based calibration. Computing $b$ uses both $\lambda$ and $\mu$, and the centering and quantiles use the integrated correlation powers $v_j$. The size of the optimum follows since $V(b)\sim a\log b$. More precisely $\log b=\log\log n-\log\log\log n+o(1)$, so with the logarithmic moment in Theorem~\ref{th:price} the additive centering at infinity is $a(\log\log n-\log\log\log n)+\lim_{q\to\infty}(V(q)-a\log q)+o(1)$.

We will also need
\begin{equation}\label{Ginfty}
 S(\infty)-\sum_{j=m}^b v_jg_j^2=\Op(b^{-3/4}).
\end{equation}
By \eqref{Genergy} and the low-order bound, consider the Gaussian quadratic form with matrix $\diag(\sqrt v)(Q-P^{(b)})\diag(\sqrt v)$, where $P^{(b)}$ projects on $0,\ldots,b$. The squared row norms of the projection difference are $|Q_{jj}-\one_{\{j\le b\}}|$. They sum to $O(\sqrt b)$, with the sum outside $|j-b|\le C_1\sqrt b$ negligible to all powers by localization in both directions. Symmetry gives the same for columns. Hence twice the squared Hilbert--Schmidt norm of the weighted matrix, the variance, is $O(b^{-3/2})$. In the trace subtract $v_b$ from each weight since the projection ranks agree. On the band $|v_j-v_b|=O(b^{-3/2})$, so the trace is $O(b^{-1})$. This proves \eqref{Ginfty}.

\subsection{The mean on typical windows}

On $M\le d$ the squared norm of $D_{>K_0}Y$ has expectation with the event indicator $O(1/b)$ by \eqref{Gvar} through $d$ and \eqref{Ytail} above. Replacing $Y$ by $D_{\le K_0}Y$ therefore costs $O(\sqrt{(1+\log b)/b})$ in restricted projected energy expectation, uniformly in deterministic $J$. For the lower vector we can now drop the indicator. By \eqref{fourlow}, \eqref{blockerror} and Cauchy--Schwarz its squared norm on $M>d$ has expectation at most $C(1+\log b)\PP(M>d)^{1/2}+o(1)=o(1)$.

The resulting unrestricted expectation can use $D_{\le K_0}G$ instead. The covariance difference is positive semidefinite with trace at most \eqref{tracediff}, also after applying any deterministic contraction. Restore the finitely many rows through $b$ at cost $o(1)$ by \eqref{Gvar} and Cauchy--Schwarz. The split at $j_0$ above gives $V(J\wedge b)+o(1)$ for these projected Gaussian energies in expectation uniformly. This proves \eqref{meantyp}, including infinity. Subtraction from \eqref{meanall} gives \eqref{meanrare}. Sharpness in Theorem~\ref{th:price} follows next.

\section{How the gain changes near the cutoff}\label{sec:transition}

Let $A=2\sqrt\mu\cos\Phi$ for $\Phi$ uniform on $[0,\pi]$, with distribution function $F_A$. Define
\begin{align*}
 q(x)&=\PP(A>x),& H(x)&=\E(A-x)_+=\int_x^\infty q(t)\dd t,\\
 J_x&=\lfloor b+x\sqrt b\rfloor,& R(J)&=S(\infty)-S(J),\qquad
 h_b(J)=v_b\sum_{j>J}Q_{jj}.
\end{align*}
Whenever a budget is below $m$ use the empty projection. The following path limits use the uniform topology on compact sets, with linear interpolation or equivalently the step paths with vanishing maximal jumps there.

\begin{theorem}[Transition and local coefficients]\label{th:trans}
Uniformly for $x$ in compact sets, in probability,
\begin{align}
 \sqrt b\,R(J_x)&\ \longrightarrow\ aH(x),\label{bend}\\
 \sqrt b\left(S(J_x)-\sum_{m\le j\le J_x\wedge b} v_jg_j^2\right)
 &\ \longrightarrow\ a\{(-x)_+-H(x)\}\label{signedbend}
\end{align}
on the given coupling. At finer resolution the path satisfies
\begin{equation}\label{brown}
 \{b^{3/4}(R(J_x)-h_b(J_x))\}_x
 \ \Rightarrow\ \{\sqrt2\,a B(H(x))\}_x
\end{equation}
for standard Brownian motion $B$. For $j=b+x\sqrt b+o(\sqrt b)$ and fixed integer offsets $s$, the vector of $\sqrt b\, Z_{j+s}$ has a centered Gaussian limit with covariance at $s,t$ equal to $aK_x(s-t)$, where
\begin{equation}\label{Kbulk}
 K_x(l)=\frac1{2\pi}\int_{-\pi}^{\pi}
 \one_{\{x+2\sqrt\mu\cos u\le0\}} e^{ilu}\dd u .
\end{equation}
\end{theorem}

In particular $H(0)=2\sqrt\mu/\pi$. Every comparison path constant from $b$ onward has uniform error at least $R(b)/2$, proving sharpness independently of coupling. The actual covariance of the scaled fixed offsets tends to $a$ times the identity. For $-r<x<r$, \eqref{Kbulk} gives adjacent covariance $-a\sqrt{1-x^2/r^2}/\pi$ and variance $a q(x)<a$. For $x\le-r$, $K_x(l)=\one_{\{l=0\}}$, so the second moments pass to the limit there. For $x\ge r$ the limiting vector is zero and the actual variances still tend to $a$. The exact projected trace in \eqref{brown} avoids an unstated rate in either the arcsine limit or $v_b\sim a/b$.

\subsection{From the count approximation to a projection}

On the orders above $j_0$ of Section~\ref{sec:price} put
\[
 Z^{\rm flat}=\sqrt{v_b}\,U^*D_{\le b}\eta .
\]
It has covariance $v_b Q$. On this range we have
\begin{equation}\label{restricted}
 \E\sum_{j>j_0}|Z^{\rm G}_j-Z^{\rm flat}_j|^2=O(b^{-3/2}).
\end{equation}
Indeed the $O(\sqrt b)$ relevant count rows contribute $O(b^{-2})$ each by \eqref{flatrow} and contraction. For the other rows use the squared matrix tail bound in Lemma~\ref{lem:local} and bounded covariance, as in the split at $j_0$. Either restricted vector has norm $\Op(b^{-1/4})$. Hence \eqref{Genergy}, applied also at infinity, gives
\begin{equation}\label{flatenergy}
 \sup_{J\ge j_0}\left| R(J)-\sum_{j>J}(Z^{\rm flat}_j)^2\right|=\Op(b^{-1}).
\end{equation}

\subsection{Local spectral projections}

The matrix $Q$ is the spectral projection of $(\mathcal J-bI)/\sqrt b$ onto $(-\infty,0]$. At $j=b+x\sqrt b+o(\sqrt b)$ its fixed-offset entries converge to \eqref{Kbulk}. Indeed for each fixed power of the centered matrix, an entry is a sum over paths of bounded length. At fixed offsets the diagonal tends to $x$ and the adjacent coefficients to $\sqrt\mu$ on the two-sided integer lattice. The limiting operator has Fourier multiplier $x+2\sqrt\mu\cos u$. Thus spectral moments converge for every finite offset vector. The limiting measures have compact support, second moments give tightness and higher moments uniform integrability. Moment determinacy and absence of an atom at zero give convergence of the projections by polarization. This is the shifted Jacobi argument behind the arcsine asymptotic, compare \cite{SS,BO}.

In particular $Q_{jj}\to q(x)$ by symmetry of $A$. Taking the centering index equal to the column index proves the arcsine limit for the probability weights $U_{kj}^2$ at $(k-j)/\sqrt j$. By \eqref{sign} the same holds for rows. Their largest atom tends to zero by continuity of the limit. The distribution functions converge uniformly, by partitioning a compact interval at continuity points and bounding the tails. We will also use
\begin{equation}\label{mixedrow}
 \sum_{m\le j\le k+x\sqrt k}U_{kj}U_{k-1,j}
 \longrightarrow f(x):=\frac1\pi\sqrt{(1-x^2/(4\mu))_+}
\end{equation}
uniformly in $x$. Indeed with the indices interchanged, the signed symmetry reverses the first off-diagonal sign, giving minus the first Fourier coefficient of $\one_{\{2\sqrt\mu\cos u\le x\}}$, which evaluates to $f$. Uniformity follows by polarizing the positive spectral measures of the sum and difference of two adjacent vectors, whose limits have continuous distribution functions. Removing the fixed low orders costs $o(1)$ by localization.

For the local coefficient result choose $C_1>|x|+r$. After multiplication by $\sqrt b$, \eqref{finevec} and \eqref{restricted} have vanishing errors. The single changed count row between $U^*T$ and $Z^{\rm G}$ has coefficient $\Op(b^{-1/2})$ and vanishing entries by the row limit. Thus the Gaussian projection gives \eqref{Kbulk} also for the observations.

\subsection{Quadratic fluctuations}

The convergence of the diagonal is uniform on compact rescaled intervals by the sequential result and continuity. Each shifted row of $Q$, extended by zero at missing indices, converges strongly in $\ell^2(\Z)$ to the Fourier row in \eqref{Kbulk}. Indeed its squared norm equals $Q_{jj}$ by projection, and the limiting squared norm is $q(x)$ by Parseval. In particular squared tails beyond offset $l$ vanish uniformly on compact rescaled intervals as $l\to\infty$ after the limsup in $b$, by subsequence compactness.

Riemann summation and the far upper bound from Lemma~\ref{lem:local} using $k\le b$ yield $\sqrt b\,h_b(J_x)\to aH(x)$ compact-uniformly. For $x\le y$,
\begin{equation}\label{clock}
 \frac1{\sqrt b}\sum_{j>J_y,\ i>J_x}Q_{ji}^2\longrightarrow H(y).
\end{equation}
Without the restriction on $i$ this is the diagonal sum divided by $\sqrt b$. Drop the first $l$ rows above $J_y$ at cost at most $l/\sqrt b$, then the excluded offsets exceed $l$ in magnitude. The uniform row tail and negligible far upper sum prove \eqref{clock}. The projection identity puts a single power of $q$ in the variance clock.

The covariance of two centered Gaussian tail energies is $2v_b^2$ times the double sum in \eqref{clock}, by the fourth Gaussian moment. After multiplication of each variable by $b^{3/4}$ the covariance tends to $2a^2H(\max(x,y))$. Diagonalize a fixed linear contrast of these forms in the $b+1$ count normals. The largest absolute eigenvalue is bounded by $C b^{3/4}v_b=O(b^{-1/4})$ by contraction and their squared sum converges. The log characteristic function of the weighted centered normal squares has the Gaussian expansion with remainder bounded at fixed argument by a constant times the maximum weight times the squared sum. This proves the finite-dimensional limit, including zero variances.

The fourth moment of a centered Gaussian quadratic form is bounded by a constant times its squared variance by the same diagonalization and expansion. For a mesh increment across $l$ consecutive orders the scaled variance is at most $2b^{3/2}v_b^2 l\le C l/\sqrt b$ by the row norm bound. This gives fourth moment $O(|x-y|^2)$ on the mesh and for linear interpolation, using the fourth power of the fractional length within a cell and splitting a general increment into at most three parts. The continuity tightness criterion applies. A union bound on the fourth moments gives vanishing maximal mesh jumps on compact sets. Equation~\eqref{flatenergy} transfers the result to \eqref{brown} and hence \eqref{bend}. Finally \eqref{Ginfty} and the mean and variance of the independent squares give \eqref{signedbend}, since $\sqrt b\sum_{J_x<j\le b}v_jg_j^2\to a(-x)_+$ in probability, uniformly on compact sets by monotonicity.

For every fixed $\epsilon>0$, $R(\lfloor b+(r+\epsilon)\sqrt b\rfloor)$ is negligible to all powers in probability. On $M\le d$, \eqref{Ytail} allows discarding all rows above $d+s$ at any prescribed polynomial precision by choosing fixed $s$ large enough. Apply Lemma~\ref{lem:local} to the remaining rows and use $\norm Y=\Op(\sqrt{\log b})$. This gives no relative estimate of such small order tails.

\section{The outer edge}\label{sec:edge}

Set $D=(\mu b)^{1/6}$ and $j_*=b+2\sqrt{\mu b}$ in this interval experiment.
\begin{theorem}[Residual energy at the edge]\label{th:airy}
As a compact-uniform tail process,
\begin{equation}\label{edge}
 b R(\lfloor j_*+sD\rfloor)\ \Rightarrow\
 a\int_s^\infty \mathcal A(x)^2\dd x,\qquad
 \mathcal A(x)=\int_0^\infty\Ai(x+u)\dd B_0(u),
\end{equation}
where $B_0$ is standard Brownian motion. The limiting processes in \eqref{brown} and \eqref{edge} and the variable $W$ in \eqref{Wlaw} are mutually independent in joint convergence. The transition, local coefficient and edge limits each hold jointly with $(M-d+1,C_\theta)$ along any subsequence with $\theta\to\theta_0\in[0,\infty]$. The limiting pair is independent of the Gaussian inputs to those limits. Its law is $(\one_{\{\mathcal N_{\theta_0}>0\}},C_{\theta_0})$ for $0<\theta_0<\infty$, the constant $(0,0)$ for $\theta_0=0$, and $(1,N(0,2))$ for $\theta_0=\infty$.
\end{theorem}

\paragraph{The prior projection theorem.}
By \eqref{sign},
\[
 (-1)^{i+j}Q_{ij}=\sum_{k=0}^{b} U_{ik} U_{jk}.
\]
Write $M'=b+1$ and $\alpha_{\rm J}=\mu M'$. The generating function in \cite[p.~277]{Joh} gives the polynomials $e_k$ of \eqref{char}. Multiplying their three-term recurrence by $e_k$ at the other count, subtracting the interchanged expression and summing $0\le k<M'$ telescopes to the Christoffel--Darboux kernel \cite[(3.21)]{Joh}. Its diagonal by continuity is
\[
 \sqrt{\alpha_{\rm J}}\,\pi_i
 \bigl[e'_{M'}(i)e_{M'-1}(i)-e'_{M'-1}(i)e_{M'}(i)\bigr],
\]
where primes differentiate the count argument. This corrects the repeated product in the printed (3.22). For this projection Johansson's Lemma 4.1, (4.5)--(4.7), gives the upper-tail trace bounds and the compact-uniform Airy kernel limit on the rescaled lattice, including the regime $\alpha_{\rm J}/M'=\mu$ fixed. His center and scale become
\[
 M'+\mu+2\sqrt{\mu M'},\qquad
 (1+\sqrt{\mu/M'})^{2/3}(\mu M')^{1/6}.
\]
These differ from $j_*,D$ by $O(1)$ in center and a relative $o(1)$ in scale. The turning point is also treated in \cite[Theorem 3 and Section 4.1]{HLZ}. To specify the driving count coordinates for joint convergence, we give a direct factor estimate in Appendix~\ref{app:airy}. The statistic here is an integrated square of a Gaussian field. Its use does not presume a determinantal model of the observed counts.

\begin{proof}
For $k\le b$ put $u=(b-k)/D$ and for order $j$ put $x=(j-j_*)/D$. Extend $D U_{jk}$ as steps on the rectangles $[x,x+1/D)\times[u,u+1/D)$ and by zero elsewhere. Lemma~\ref{lem:airy} below gives convergence in $L^2([s_0,\infty)\times[0,\infty))$ to $\Ai(x+u)$ for each fixed $s_0$. Absorb $(-1)^k$ into the count normals $\eta_k$ and realize the resulting independent normals as $\sqrt D$ times Brownian increments on the count cells. Then the step field
\[
 \sqrt{bD}\,(-1)^j Z^{\rm flat}_j
\]
converges in this realization in second mean in $L^2([s_0,\infty))$ to $\sqrt a\,\mathcal A$, by the white noise isometry and $b v_b\to a$. Its integrated squares over all tails converge uniformly by Cauchy--Schwarz. Rounding the endpoints by at most a cell is harmless by absolute continuity of the limiting integral.

The energy error in \eqref{flatenergy} alone has the same scale as \eqref{edge}. On the tail beginning at $s_0$ use instead \eqref{restricted}, with vector error $\Op(b^{-3/4})$. The single changed count row $d=b$ or $b+1$ has coefficient $\Op(b^{-1/2})$ but its restricted squared mass tends to zero by the row arcsine limit, since the lower endpoint tends on that scale to $2\sqrt\mu$ with no atom. The remaining norm error is $\op(b^{-1/2})$ by \eqref{finevec}. Thus the data and the Gaussian field differ by $\op(1)$ in the tail norm after multiplication by $\sqrt b$, proving \eqref{edge}.

For joint convergence approximate $W$ by a fixed partial sum in the coupling \eqref{coarse}. The flat fields above $j_0$ need only count normals $k\in[b-C_2\sqrt b,b]$ at any polynomial accuracy by localization. Each fixed low $g_j=\sum_k U_{kj}\eta_k$ can omit that band with vanishing error. For independence of the two processes, first approximate the edge by $0\le b-k\le C D$ and then let $C\to\infty$, using the squared kernel tail estimate. In the centered forms of \eqref{brown} remove these inputs and recenter at the new mean. For each scaled contrast the matrix change has rank at most $2(CD+1)$ and operator norm $O(b^{-1/4})$, so its centered variance cost is $O((CD+1)b^{-1/2})=o(1)$. The remaining inputs are disjoint. This proves independence on finite lists and then for the tight processes.

The compound input in \eqref{proxy} is independent of the entire Gaussian sequence. The maximum rule \eqref{maxrule} allows replacement of $M-d+1$ by the Poisson hit indicator. At a positive finite limiting rate, continuity of the Poisson probabilities and the conditional mark laws give convergence of the pair. At zero the hit probability vanishes and $-\sqrt\theta\to0$ on a miss. At infinity the indicator tends to one in probability and the characteristic function computation in Section~\ref{sec:palm} gives the normal limit. The observation errors for the transition, local coefficients and edge vanish at their respective scales, so the Gaussian limits retain independence from this limiting pair.
\end{proof}

\section{Rare counts and relative probabilities}\label{sec:rare}

Use $J(k,x)=\lfloor k+x\sqrt k\rfloor$, with empty and unlimited projections at the two ends. In this section a path indexed by $x$ includes the endpoints and uses the uniform metric. Put $F_A(x)=\PP(2\sqrt\mu\cos\Phi\le x)$ as before.

\begin{theorem}[Rare cells]\label{th:rare}
For $n\to\infty$ and any sequence $k\ge d+1$,
\begin{align}
 \PP(M\ge k)&\sim\PP(M=k)\sim\nu_k,\qquad
 \E[Y_k^2\one_{\{M=k\}}]\sim a/k .\label{carrier}
\end{align}
Conditionally on $M=k$ or $M\ge k$ there is a coupling with an ordinary window $Y^{(0)}$ and an independent mean-one exponential $E$ such that
\begin{equation}\label{ordinaryplus}
 Y=Y^{(0)}+c_k E\delta_k+\op(c_k)\quad\text{in }\ell^2 .
\end{equation}
If $k\nu_k\log b\to0$, in particular for $k\ge d+2$, then conditionally $S(J(k,x))/c_k^2\Rightarrow E^2F_A(x)$ as a path.

More generally let $k\to\infty$ with $n=n_k\ge n_0>0$, allowing fixed positive $n$. If $\nu_k=O(k^{-3/2})$, then for every fixed $t>0$ and $x\in[-\infty,\infty]$,
\begin{align}
 \frac{\PP\{S(J(k,x))>tc_k^2\}}{\nu_k}
 &\longrightarrow \exp\{-\sqrt{t/F_A(x)}\},\label{relative}\\
 \frac{k}{a}\E[S(J(k,x))\one_{\{M=k\}}]&\longrightarrow F_A(x)\label{rowmean}
\end{align}
with zero on the right of \eqref{relative} when $F_A(x)=0$. The convergence in \eqref{rowmean} is uniform in $x$.
\end{theorem}

\begin{proof}
First let $\nu_k\to0$, which holds in both settings. Then $\PP(N_k>0)=o(1)$ and \eqref{addone} gives $\PP(N_k^*=1)\to1$. Equation~\eqref{biased} implies $\PP(N_k=1)\sim\nu_k$ and $\E[N_k\one_{\{N_k>1\}}]=o(\nu_k)$. The initial tail is $O(\pi_k)=o(\nu_k)$ since $nk\to\infty$. Also $\PP(M>k)=o(\nu_k)$ by \eqref{exceed}. Both conditional laws thus differ from the biased law by $o(1)$ in total variation, since on exactly one crossing the bias is constant. This gives the probability asymptotics and \eqref{ordinaryplus} by Lemma~\ref{lem:insert}. By \eqref{Gvar}, $Y_k^{(0)}/c_k\to0$ in probability. Testing the conditional top coordinate divided by $c_k$ against $\min(u^2,C)$ and sending $C$ to infinity gives
\[
 \liminf k\E[Y_k^2\one_{\{M=k\}}]\ge\tau\E E^2=2\tau
\]
since $k\nu_k c_k^2=\tau$. Equation~\eqref{Gvar} gives the matching upper bound, proving \eqref{carrier} also for the second setting. For growing windows with $k\nu_k\log b\to0$ the ordinary norm is $\Op(\sqrt{\log b})=\op(c_k)$ by Theorem~\ref{th:price}. Project \eqref{ordinaryplus} and use uniform row arcsine convergence from Section~\ref{sec:transition}. This proves the conditional path result. The asserted inclusion for $d+2$ and above follows by \eqref{numax} and the factorial recursion, which gives $\nu_k=O(k^{-3/2})$ there.

\paragraph{Excluding imitation by lower counts.}
A conditional spike law alone does not imply \eqref{relative}. We show, when $\nu_k=O(k^{-3/2})$, that $D_{<k}Y=V_1+V_2$ with
\begin{equation}\label{rarecontrol}
 \E\norm{V_2}^2=o(c_k^2\nu_k),\qquad
 \E\norm{V_1}^8=o(c_k^8\nu_k).
\end{equation}
Use the conditional projection of Section~\ref{sec:gauss} at $H=k^z$ with $z\delta>3$ for $V_1$. The error is $O(kH^{-\delta})=o(1/k)$ by \eqref{cuterror}. Partition into consecutive blocks of length $B=2H$ and a possibly shorter last block. Within each parity the conditional block vectors are independent. Write $B_{li}$ for the normalized contribution from block $l$ at count $i<k$. For either parity the summed variances in that coordinate are bounded by $C/(1+i)$ by covariance positivity and \eqref{Gvar}.

For independent centered scalars the eighth moment of the sum is bounded by a universal constant times the fourth power of summed variances plus the sum of eighth moments. Indeed expand, discard singletons, and bound each multiplicity pattern $s_1,\ldots,s_h\ge2$, $\sum s_j=8$, by a constant times $\prod_j\sum_l\E|B_{li}|^{s_j}$. Interpolating the sums between powers two and eight gives a weighted geometric mean of the two stated bounds. Combining parities and using the triangle inequality in $L^4$ for the sum of squares gives
\begin{equation}\label{eight}
 (\E\norm{V_1}^8)^{1/4}
 \le C\log(2k)+C\sum_{i<k}\left(\sum_l\E|B_{li}|^8\right)^{1/4}.
\end{equation}
For $i<k/2$, Jensen gives $\sum_l\E|B_{li}|^8\le C B^7 n^{-3}\pi_i^{-3}$. Relative to $c_k^8\nu_k=\tau^7 k^{-7}n^{-3}\pi_k^{-3}$ this is negligible to all powers by the factorial ratio, even after summation. The polynomial subtraction alone at higher $i$ satisfies the same bound with $\pi_i^{-3}$ replaced by one. For $k/2\le i<k$ the raw term has bound $C n^{-3}\pi_i^{-3}i^{-7}=C' c_i^8\nu_i$ by \eqref{pulse} with $l=8$ and conditional Jensen, summing the block lengths to $n$. Its contribution on the right of \eqref{eight} is at most
\[
 C\sum_{k/2\le i<k} i^{-1}\nu_i^{-3/4}
 \le C' k^{-1}\nu_{k-1}^{-3/4}=o(c_k^2\nu_k^{1/4})
\]
by the factorial recursion. The logarithm is also negligible since $k\nu_k^{3/4}=O(k^{-1/8})$. This proves \eqref{rarecontrol} without using an eighth moment estimate for the full long-range integral.

On $M\le k$ use only the low subtraction for coordinates above $k$, and on $M<k$ include $k$ as well. In either case the squared tail with the event indicator has expectation at most
\[
 C n\pi_k(1+k^{2m} n^{-\epsilon_0})=o(1/k).
\]
Here $\nu_k n^{-\epsilon_0}=\nu_k^{1-\epsilon_0}(k\pi_k/\tau)^{\epsilon_0}$ is negligible to all powers. By Markov's inequality and \eqref{rarecontrol}, the probability on $M<k$ of squared norm exceeding any fixed positive multiple of $c_k^2$ is $o(\nu_k)$. On $M=k$, H\"older's inequality gives
\[
 \E[\norm{V_1}^2\one_{\{M=k\}}]
 \le(\E\norm{V_1}^8)^{1/4}\PP(M=k)^{3/4}=o(c_k^2\nu_k).
\]
Thus on this event the error from retaining only $Y_k\delta_k$ is negligible in conditional second mean at scale $c_k$. By \eqref{carrier} the exponential limit of the scaled top coordinate has the matching second moment. Projecting onto any budget and using Cauchy--Schwarz gives \eqref{rowmean} by uniform row convergence. Convergence in conditional probability of the approximation and continuity at positive thresholds give the conditional tail, including zero limits for $F_A=0$. Since $\PP(M>k)=o(\nu_k)$, the three maximum ranges prove \eqref{relative}.
\end{proof}

\begin{proposition}[The adjacent level]\label{prop:adjacent}
Let $k\to\infty$ with $n=n_k\ge n_0>0$ and $\nu_k=O(k^{-5/2})$. For $n\to\infty$ this includes $k\ge d+3$. Define the exact row mass
$B_k(x)=\sum_{m\le j\le J(k,x)}U_{kj}^2$. Conditionally on $M=k$ or $M\ge k$, jointly as a uniform path and a scalar,
\begin{equation}\label{adjacent}
 \left(\sqrt k\left[\frac{S(J(k,x))}{S(\infty)}-B_k(x)\right],
          \frac{S(\infty)}{c_k^2}\right)
 \ \Rightarrow\
 \left(2\sqrt\mu\, f(x)\frac{E_-+E_+}{E_0}, E_0^2\right)
\end{equation}
where $f$ is given by \eqref{mixedrow} and the three exponentials are independent of mean one.
\end{proposition}
\begin{proof}
Work under \eqref{biased} by the total variation comparison. The ordinary path never reaches $k-1$ with probability tending to one by \eqref{exceed}. The coordinates below it have norm $\Op(\sqrt{\log k})=\op(c_k/\sqrt k)$ by \eqref{Gvar}. On this absence event the higher coordinates have restricted squared expectation at most $C n\pi_{k-1}(1+k^{2m}n^{-\epsilon_0})=o(c_k^2/k)$ as above. The changed coordinates below $k-1$ cost $\Op(c_k/k)$ by \eqref{lower}, and the local change of the polynomial subtraction is negligible to all powers relative to $c_k$ by its proof.

With high probability there is no further outward birth seeing at least $k-2$ in the changed neighborhood, by \eqref{stay} and insertion as in Lemma~\ref{lem:insert}. The top two levels are therefore determined by the first two losses on the right and the first loss on the left. On scale $k/\tau$ the first two smallest fresh residuals and smallest fresh age converge jointly to $(E_0,E_0+E_+,E_-)$. Indeed the chance for a fresh cover to fall on either specified side in a bounded scaled bin of length $t$ is $t/k+o(1/k)$. For a single cover the chance to lie within $C/k$ of both ends is at most $C\PP(L\le2C/k)/(k\tau)=o(1/k)$ by integrating possible ages. Hence the multinomial generating functions for disjoint bounded bins on the two sides converge to the product for two independent unit-rate Poisson processes. For example the single-cover generating function is $1+k^{-1}\sum t_i(z_i-1)+o(k^{-1})$ and is raised to power $k-1$. This gives the spacing claim by counting in intervals. The new length exceeds these times with high probability, and the stays fit on both sides by uniformity of $T_0$.

Thus $Y_k/c_k$ and $\sqrt k Y_{k-1}/c_k$ for the biased path converge jointly to $E_0$ and $\sqrt\mu(E_-+E_+)$, using $\pi_k/\pi_{k-1}=\mu/k$. The other coordinates have combined norm $\op(c_k/\sqrt k)$ by the preceding norm estimates and the absence of higher visits. Expand the ratio using the actual top coordinate in both numerator and denominator. The two full rows are orthogonal, the squared adjacent term is $\Op(c_k^2/k)$ and only the mixed term survives at the stated precision by \eqref{mixedrow} and $E_0>0$ almost surely. All projection errors are uniform by contraction. This proves \eqref{adjacent} without requiring a rate for the row distribution functions. The ratio of exponentials in the limit has distribution function $(t/(1+t))^2$ for $t\ge0$ by conditioning on the numerator, hence median $1+\sqrt2$ and infinite mean.
\end{proof}

\section{Scope of the measurements}

The scale statistic resolves portions of a compensated overlap fluctuation in fixed logarithmic ranges. Its centered letter score has zero tilted mean for proportional masses, where this construction gives no scale separation. The moving parameter describes an experiment with nested inputs and a fixed order. The proof constants in that experiment depend on the order, and the simultaneous-test criterion uses a fixed grain law.

In the interval experiment a single draw of \eqref{proxy} supplies all budgets jointly. The observation is continuous with a constant spatial test, a known mean and a fixed cancellation depth. The calibration uses the model parameters specified in Section~\ref{sec:price}. The relative probabilities in \eqref{relative} concern fixed positive thresholds under the stated rate restriction.

\appendix
\section{A Charlier factor estimate for the exterior quadrant}\label{app:airy}

Here we supply the analytic detail used in the joint edge argument, independently of the projection theorem cited in Section~\ref{sec:edge}. Keep $D=(\mu b)^{1/6}$, $x=(j-b-2D^3)/D$ and $u=(b-k)/D$.

\begin{lemma}\label{lem:airy}
For fixed $s_0$ and $C_3>2\sqrt\mu$, throughout $x\ge s_0$, $u\ge0$, $|k-b|,|j-b|\le C_3\sqrt b$,
\begin{equation}\label{airybound}
 |D U_{jk}|\le C e^{-x-u},\qquad
 D U_{jk}=\Ai(x+u-\mu/D)+O(D^{-2})
\end{equation}
where the second assertion is on compact sets of $(x,u)$. Outside this rectangle in the specified quadrant the sum of squared entries is negligible to all powers of $b$. In particular the step kernels of Section~\ref{sec:edge} converge in squared integral norm.
\end{lemma}
\begin{proof}
The exterior sum follows from Lemma~\ref{lem:local} and \eqref{sign}, since either violation forces $j-k>(2\sqrt\mu+\epsilon)\sqrt b$ for some fixed $\epsilon>0$ eventually, with $k\le b$. In the rectangle set $t_0=\sqrt{\mu/b}$ and $w=D^{-1}+i\phi$. Extract the coefficient of degree $k$ in \eqref{char} at count $j$ on the circle $z=t_0^{-1}e^{-w}$. Reversing the orientation gives
\begin{align}
 U_{jk}&=e^{-\mu/2}\sqrt{k!/j!}\,b^{(j-k)/2}
 \int_{-\pi}^{\pi}\exp\{-(j-k)w-D^3e^{-w}
                       +j\log(1+t_0 e^w)\}\frac{d\phi}{2\pi}.\label{contour}
\end{align}
The prefactor is bounded by summing $\log(i/b)$ between $k$ and $j$. The exponent equals
\[
 2D^3\sinh w-(j-k)w+(j-b)t_0 e^w-\tfrac12 j t_0^2e^{2w}+O(b^{-1/2}).
\]
The terms starting with $(j-b)t_0$ are bounded. The first two terms have combined real part
\[
 2D^3[\sinh(1/D)-1/D]-(x+u)-2D^3\sinh(1/D)(1-\cos\phi)
 \le C-x-u-cD^2\phi^2.
\]
Integration gives the first bound in \eqref{airybound}.

For compact rescaled arguments put $z'=1+iD\phi$. On $|\Im z'|\le D^{1/10}$ the first two terms are $z'^3/3-(x+u)z'+O(D^{-2}|z'|^5)$ and the next two are
$3\mu/2+\mu z'/D+O(D^{-2}(1+|z'|^2))$, since $t_0=\mu/D^3$. The logarithm of the prefactor in \eqref{contour} is $-3\mu/2+O(D^{-2})$. Indeed the sum of $\log(i/b)$ from $k+1$ through $j$ is $2\mu+O(D^{-2})$ by the linear term, using $j-b=2D^3+O(D)$ and $k-b=O(D)$. The constants cancel. The remainders are uniformly small on this truncated line and integrate against the Gaussian bound at cost $O(D^{-2})$ after multiplication by $D$. Outside, the same bound and the vertical Airy integral have tails smaller than any power. Using
\[
 \Ai(y)=\frac1{2\pi i}\int_{1-i\infty}^{1+i\infty}
         \exp(z^3/3-yz)\dd z
\]
gives \eqref{airybound}. The vertical contour follows from the standard Airy integral \href{https://dlmf.nist.gov/9.5.E4}{DLMF 9.5.4} by horizontal segments at imaginary parts $\pm R$ between real parts $1$ and $R/\sqrt 3$. On those segments the real part of $z^3/3-yz$ for real $y$ is $h^3/3-hR^2-yh$, where $h=\Re z$, so the connecting integrals vanish as $R\to\infty$. Finally apply dominated convergence to the step extension in the rectangle using the exponential bound with $s_0-1$ for partial cells. Each step has area $D^{-2}$, so the squared integral outside the rectangle is at most the exterior squared matrix sum. This proves the asserted squared integral convergence.
\end{proof}

\section*{AI disclosure}

This contribution contains a mix of human-written and AI-generated text. Mark Gladden directed the research at EQP AI, selected the problems, substantially developed performant research and validation methods, and oversaw the work. Astra 6.3 and generative AI assisted with mathematical derivations, literature analysis, critique, and manuscript preparation. The results are presented with written proofs. No human proof verification or formalization is claimed.


\clearpage
\begin{thebibliography}{99}
\small\raggedright
\setlength{\itemsep}{5pt plus 1pt minus 1pt}

\bibitem{Ald} D.~J. Aldous.
\emph{Probability Approximations via the Poisson Clumping Heuristic}.
Springer, 1989.

\bibitem{Alm} S.~E. Alm.
Approximations of the distributions of scan statistics of Poisson processes.
In J.~Glaz and N.~Balakrishnan (eds.), \emph{Scan Statistics and Applications},
Chapter 5, Birkh\"auser, 1999.

\bibitem{AM} G.~Alsmeyer and M.~Meiners.
Fixed points of the smoothing transform: Two-sided solutions.
\arxiv{1009.2412v2}.

\bibitem{Bac} E.~Bacry, A.~Gloter, M.~Hoffmann and J.-F. Muzy.
Multifractal analysis in a mixed asymptotic framework.
\arxiv{0805.0194v1}.

\bibitem{BB} A.~D. Barbour and T.~C. Brown.
Stein's method and point process approximation.
\emph{Stochastic Process. Appl.} \textbf{43} (1992), 9--31.

\bibitem{BDS} H.~Bierm\'e, O.~Durieu and D.~Surgailis.
Limit distribution of the sample volume fraction of Boolean set.
\arxiv{2505.13340v3}.

\bibitem{BE} H.~Bierm\'e and A.~Estrade.
Poisson random balls: Self-similarity and X-ray images.
\emph{Adv. Appl. Probab.} \textbf{38} (2006), 853--872.

\bibitem{BSY} O.~Bobrowski, M.~Schulte and D.~Yogeshwaran.
Poisson process approximation under stabilization and Palm coupling.
\arxiv{2104.13261v1}.

\bibitem{BO} A.~Borodin and G.~Olshanski.
Asymptotics of Plancherel-type random partitions.
\arxiv{math/0610240v2}.

\bibitem{BD} J.-C. Breton and C.~Dombry.
Rescaled weighted random balls models and stable self-similar random fields.
\arxiv{0807.4700v2}.

\bibitem{BDf} J.-C. Breton and C.~Dombry.
Functional macroscopic behavior of weighted random ball model.
\arxiv{1002.4985v1}.

\bibitem{BG} J.-C. Breton and R.~Gobard.
Infinite dimensional functional convergences in random balls model.
\emph{ESAIM Probab. Stat.} \textbf{19} (2015), 782--793.

\bibitem{CMU} M.~D. Cattaneo, R.~P. Masini and W.~G. Underwood.
Yurinskii's coupling for martingales.
\arxiv{2210.00362}.

\bibitem{CD} S.~Chatterjee and P.~Diaconis.
The sample size required in importance sampling.
\arxiv{1511.01437}.

\bibitem{DST} L.~Decreusefond, M.~Schulte and C.~Th\"ale.
Functional Poisson approximation in Kantorovich--Rubinstein distance with applications to $U$-statistics and stochastic geometry.
\emph{Ann. Probab.} \textbf{44} (2016), 2147--2197. \arxiv{1406.5484v3}.

\bibitem{DVZ} C.~D\"obler, A.~Vidotto and G.~Zheng.
Fourth moment theorems on the Poisson space in any dimension.
\arxiv{1707.01889v2}.

\bibitem{DZ} M.-C. D\"uker and P.~Zoubouloglou.
Breuer--Major theorems for Hilbert space-valued random variables.
\arxiv{2405.11452}.

\bibitem{Ein} J.~H.~J. Einmahl.
Poisson and Gaussian approximation of weighted local empirical processes.
\emph{Stochastic Process. Appl.} \textbf{70} (1997), 31--58.

\bibitem{FUW} J.~Fageot, M.~Unser and J.~P. Ward.
On the Besov regularity of periodic L\'evy noises.
\arxiv{1506.05740}.

\bibitem{Galerne} B.~Galerne.
Computation of the perimeter of measurable sets via their covariogram. Applications to random sets.
\emph{Image Anal. Stereol.} \textbf{30} (2011), 39--51.

\bibitem{G} Mark Gladden - Astra 6.3.
Cancellation in the first Betti number of age-dependent random graphs and stable limits for Poisson overlaps.
\href{https://hexagonmath.org/2612.09430v1}{Hexagon 2612.09430v1} (2026).

\bibitem{GLT} D.~Grahovac, N.~N. Leonenko and M.~S. Taqqu.
Intermittency of trawl processes.
\arxiv{1708.02762v1}.

\bibitem{Gr} R.~Griffiths.
Lancaster distributions and Markov chains with multivariate Poisson-Charlier, Meixner and Hermite-Chebycheff polynomial eigenfunctions.
\arxiv{1412.3931v3}.

\bibitem{HK} N.~Henze and B.~Klar.
Properly rescaled components of smooth tests of fit are diagnostic.
\emph{Austral. J. Statist.} \textbf{38} (1996), 61--74.

\bibitem{HLZ} X.-M. Huang, Y.~Lin and Y.-Q. Zhao.
Asymptotics of the Charlier polynomials via difference equation methods.
\arxiv{1901.06041v2}.

\bibitem{Ing} T.~Inglot.
Data driven efficient score tests for Poissonity.
\emph{Probab. Math. Statist.} \textbf{39} (2019), 115--126.

\bibitem{JanScan} S.~Janson.
Bounds on the distributions of extremal values of a scanning process.
\emph{Stochastic Process. Appl.} \textbf{18} (1984), 313--328.

\bibitem{Janson} S.~Janson.
Renewal theory in analysis of tries and strings.
\arxiv{0912.2174v1}.

\bibitem{Joh} K.~Johansson.
Discrete orthogonal polynomial ensembles and the Plancherel measure.
\emph{Ann. of Math.} \textbf{153} (2001), 259--296.
\arxiv{math/9906120v3}.

\bibitem{Kab} Z.~Kabluchko.
Limiting distributions for sums of independent random products.
\arxiv{0904.4127v2}.

\bibitem{KabL} Z.~Kabluchko.
Limit laws for sums of independent random products: The lattice case.
\arxiv{1003.1657v1}.

\bibitem{KabG} Z.~Kabluchko.
Functional limit theorems for sums of independent geometric L\'evy processes.
\emph{Bernoulli} \textbf{17} (2011), 942--968. \arxiv{0911.4139v2}.

\bibitem{KRT} Z.~Kabluchko, D.~Rosen and C.~Th\"ale.
Fluctuations of $\lambda$-geodesic Poisson hyperplanes in hyperbolic space.
\arxiv{2205.12820v2}.

\bibitem{Kaj} I.~Kaj, L.~Leskel\"a, I.~Norros and V.~Schmidt.
Scaling limits for random fields with long-range dependence.
\emph{Ann. Probab.} \textbf{35} (2007), 528--550.

\bibitem{KL} W.~C.~M. Kallenberg and T.~Ledwina.
Data-driven smooth tests when the hypothesis is composite.
\emph{J. Amer. Statist. Assoc.} \textbf{92} (1997), 1094--1104.

\bibitem{KS} J.~Kampf and E.~Spodarev.
A functional central limit theorem for integrals of stationary mixing random fields.
\arxiv{1512.03663v1}.

\bibitem{LP} G.~Last and M.~Penrose.
\emph{Lectures on the Poisson Process}.
Cambridge University Press, 2018.

\bibitem{LPST} G.~Last, M.~D. Penrose, M.~Schulte and C.~Th\"ale.
Moments and central limit theorems for some multivariate Poisson functionals.
\arxiv{1205.3033v3}.

\bibitem{LW} T.~Ledwina and G.~Wy{\l}upek.
On Charlier polynomials in testing Poissonity.
\emph{Comm. Statist. Simulation Comput.} \textbf{46} (2017), 1918--1932.

\bibitem{Ols} L.~Olsen.
Multifractal tubes.
\arxiv{1307.5223v1}.

\bibitem{PPSV} M.~S. Pakkanen, R.~Passeggeri, O.~Sauri and A.~E.~D. Veraart.
Limit theorems for trawl processes.
\arxiv{2009.10698}.

\bibitem{Pen} M.~D. Penrose.
Focusing of the scan statistic and geometric clique number.
\emph{Adv. Appl. Probab.} \textbf{34} (2002), 739--753.

\bibitem{PS} V.~Pilipauskait\.e and D.~Surgailis.
Anisotropic scaling of random grain model with application to network traffic.
\arxiv{1510.07423}.

\bibitem{RW} G.~A. Rempa{\l}a and J.~Weso{\l}owski.
Double asymptotics for the chi-square statistic.
\emph{Statist. Probab. Lett.} \textbf{119} (2016), 317--325.

\bibitem{RM} R.~H. Riedi and B.~B. Mandelbrot.
Inversion formula for continuous multifractals.
\emph{Adv. Appl. Math.} \textbf{19} (1997), 332--354.

\bibitem{RMB} F.~Roijers, M.~Mandjes and H.~van den Berg.
Analysis of congestion periods of an $M/M/\infty$-queue.
\emph{Performance Evaluation} \textbf{64} (2007), 737--754.

\bibitem{RSS} F.~Roueff, G.~Samorodnitsky and P.~Soulier.
Function-indexed empirical processes based on an infinite source Poisson transmission stream.
\emph{Bernoulli} \textbf{18} (2012), 783--802. \arxiv{1004.2182v3}.

\bibitem{SS} H.~Saigo and H.~Sako.
The arcsine law and an asymptotic behavior of orthogonal polynomials.
\arxiv{1407.0792v2}.

\bibitem{Sau} O.~Sauri.
Estimating non-linear functionals of trawl processes.
\arxiv{2508.19949}.

\bibitem{Str} V.~Strassen.
The existence of probability measures with given marginals.
\emph{Ann. Math. Statist.} \textbf{36} (1965), 423--439.

\bibitem{Sur} D.~Surgailis.
Scaling limits of nonlinear functions of random grain model, with application to Burgers' equation.
\arxiv{2212.12203v2}.

\bibitem{vNR} J.~van Neerven and M.~Riedle.
L\'evy measures on Banach spaces.
\arxiv{2406.09362v3}.

\bibitem{Veraar} M.~C. Veraar.
Regularity of Gaussian white noise on the $d$-dimensional torus.
\emph{Banach Center Publ.} \textbf{95} (2011), 385--398.
\end{thebibliography}
\end{document}